\documentclass[11pt,reqno]{amsart}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,array,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage[textwidth=5.76in,textheight=8.5in,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174B62}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Grain-size crossover, triple-junction closure, and three-dimensional mechanics in martensitic polycrystals},pdfauthor={123456},pdfsubject={Triple-junction holonomy, grain-size scaling, and 3D spectral elasticity of martensitic polycrystals},pdfkeywords={martensite, triple junctions, wedge disclinations, grain-size effect, spectral elasticity, electron backscatter diffraction},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\lam}{\mathrm{lam}}
\newcommand{\pc}{\mathrm{pc}}
\newcommand{\eps}{\varepsilon}
\newcommand{\BTO}{\ensuremath{\mathrm{BaTiO}_3}}
\newcommand{\FePd}{\ensuremath{\mathrm{Fe}_{70}\mathrm{Pd}_{30}}}
\newcommand{\um}{\ensuremath{\mu\mathrm m}}

\numberwithin{equation}{section}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{.5\linespacing\@plus.7\linespacing}{-.5em}{\normalfont\bfseries}}
\makeatother
\title[Grain size, triple-junction closure, and 3D polycrystal mechanics]{Grain-size crossover, triple-junction closure, and three-dimensional mechanics in martensitic polycrystals}
\author{123456}
\date{December 2026}
\begin{document}
\begin{abstract}
What changes when a stress-free martensitic match across a single planar grain
boundary must close around a three-grain junction line or operate inside grains
of finite diameter? Along a straight triple-junction line where three distinct
interface planes meet, we prove that pairwise tangential metric matching
supplies eight independent scalar equations and leaves one coaxial
rotation---the signed Frank wedge-disclination angle---about the deformed
junction axis, so orientation-preserving piecewise-affine closure has
codimension nine at fixed positive determinant. Crucially, outer rank-one
compatibility between two child simple twins in a three-variant four-leaf binary
laminate forces their uncommon-variant fractions to coincide, collapsing every
four-leaf metric sheet of \(E_4^{\lam}\) from three mixing parameters to at most
two metric degrees of freedom. Stratified semialgebraic dimension bounds prove
that for every \(t>0\) with \(t\ne1\), grain-homogeneous closed junctions in
\((E_2,E_2,K^{\pc})\), \((E_2,E_3,K^{\pc})\), \((E_2,E_4^{\lam},E_4^{\lam})\),
and \((E_4^{\lam})^3\) have Haar measure zero (even the eight pairwise metric
equations alone are Haar-null for \((E_4^{\lam})^3\)), and an explicit rational
configuration admits certified interior \((E_2,E_4^{\lam})\) matches on all
three facets individually while excluding any joint homogeneous four-leaf
solution on an open neighborhood.

We combine this kinematic theory with an exact finite-strain census of the
\(794\)-grain, \(4{,}213\)-boundary, \(5{,}605\)-observed-triple \texttt{Small
IN100} 3D FIB--EBSD network, rational plane-stress mismatch floors, calibrated
stripe-period trials, and \(100^3\)-voxel Moulinec--Suquet FFT spectral
elasticity. A standalone, notation-light section (Section~\ref{sec:takeaways})
distills four practical results independently of
Sections~\ref{sec:kin}--\ref{sec:fft}: (i)~against four-leaf partners on
representative facets, \(99.4\%\) (\(472/475\)) of grains of degree \(\ge8\) are
role-blocked, requiring one shared simple-twin branch and fraction eliminates
\(791/794\) grains (all \(279/279\) interior grains), \(13.7\%\)
(\(766/5{,}605\)) of mesh-observed complete triples form directed role cycles,
and prime-field rank-one kernel certificates exclude homogeneous \((E_3)^3\) on
all \(5{,}593\) representative (and all \(45{,}790\) regular) junction segments
for all \(t\ne1\); (ii)~under transferred \BTO\ parameters, isolated slabs
recover Arlt's \(\sqrt D\) spacing exponent and a \(2.35\text{ }\um\) median
first exit from pure variants, yet select compound twinning on only
\(136/4{,}213\) pairs at harmonic diameters (\(2{,}013\) under \(D^{-2/3}\)
branching) due to tiny isolated simple-twin floors (median
\(3.68\times10^{-4}\,\mu|t-1|^2\)); (iii)~in the coupled \(100^3\)-voxel
polycrystal, multi-neighbor frustration gives the free simple-twin network
solution mean energy \(0.0472\,\mu|t-1|^2\) (\(422.6\text{ kJ\,m}^{-3}\) in
\BTO, \(128\) times the median isolated-pair floor), exceeding the mean
optimized three-variant wall-and-fringe cost (\(0.0206\,\mu|t-1|^2\)) so
size-aware search selects three-variant mixtures in all \(794\) grains; and
(iv)~under imposed deviatoric strain (relative to free transformation dilation),
octant sub-sectors lower mean elastic energy by \(5.69\%\) (\BTO) and \(5.56\%\)
(\FePd), while regional mean energy enriches by \(1.40\)--\(2.21\times\) at
triple lines and \(1.53\)--\(2.58\times\) near quadruple points across nonzero
states (conditional on the transferred isotropic linear-elastic model).
\end{abstract}
\maketitle
\section{From a single grain boundary to a three-dimensional polycrystal}\label{sec:road}
Across a single planar grain boundary, a fine twin laminate can adjust its
variant volume fractions and overall rigid rotation to match the tangential
stretch of an adjoining crystal \cite{BC,BG,first}. Inside a three-dimensional
polycrystal, however, an interior grain typically shares boundary facets with
roughly a dozen neighbors at once; those boundary sheets meet three at a time
along triple-junction lines, and four triple lines (along with six boundary
sheets) meet at ordinary quadruple points. Two physical questions therefore
arise as soon as one steps beyond an isolated planar interface:
\begin{enumerate}
\item \emph{Multi-neighbor and triple-line closure}: Can a grain adopt a
\emph{single} homogeneous twin or nested-laminate microstructure that satisfies
all of its neighboring facets simultaneously? Even around a single triple line
where three boundary facets meet, matching in-plane lengths and angles across
each facet individually is not enough: transporting a deformed crystal frame
around all three facets can leave a residual coaxial rotation (a Frank
wedge-disclination defect) unless an additional loop-closure condition holds.
\item \emph{Finite grain size and interfacial energy}: Zero-energy kinematic
compatibility ignores the surface energy of twin walls, whose
singular-perturbation scaling under prescribed displacement boundary conditions
steepens with lamination complexity as domain size decreases \cite{RT}. In
fine-grained \BTO\ ceramics, Arlt and co-workers famously observed that lamellar
twin width scales as \(\sqrt D\) over roughly \(1\)--\(10\text{ }\um\) and that
complex banded domain hierarchies give way to simpler patterns toward the
sub-micron regime \cite{arlt85,arlt,arlt2}, while recent microscopy on \BTO\
grain boundaries links domain continuity across interfaces to local strain and
ferroelectric polarization mismatch \cite{oreilly}. When does paying interfacial
and micro-fringe energy for a three-variant hierarchy beat tolerating elastic
mismatch with simpler twins, and why do isolated bicrystal estimates differ
starkly from coupled three-dimensional polycrystals?
\end{enumerate}

While our companion paper \cite{first} analyzed exact zero-wall-energy
compatibility across individual planar facets, the present work addresses both
questions above by combining exact finite-strain triple-junction kinematics with
a complete census and \(1{,}000{,}000\)-voxel spectral-elasticity study of a
measured three-dimensional grain network. We retain the exact finite-strain
cubic-to-tetragonal wells for all kinematic and topological junction proofs, and
introduce an explicit small-strain isotropic elastocapillary and periodic
spectral elasticity model to quantify trial grain-size crossings and
three-dimensional stress localization (keeping the evidentiary boundary between
transferred-model trial minima and experimental morphology transitions explicit
throughout).

\paragraph{Two-track reader's guide.}
To keep mathematical proofs cleanly separated from directly usable physical and
experimental conclusions, the paper is organized into two tracks:
\begin{itemize}
\item \emph{Mathematical and continuum-mechanical theory
(Sections~\ref{sec:kin}--\ref{sec:fft})}: Section~\ref{sec:kin} proves the
codimension-nine triple-line closure theorem (\(8\) tangential metric equations
plus \(1\) coaxial Frank rotation angle at fixed positive determinant).
Section~\ref{sec:support} establishes the two-dimensional metric collapse of
four-leaf binary laminates, proves measure-zero rigidity of homogeneous triple
junctions up through \((E_4^{\lam})^3\), and constructs an open rational
counterexample that is pairwise compatible on all three facets yet jointly
obstructed. Section~\ref{sec:size} derives rational plane-stress mismatch floors
and calibrated stripe-period trial laws, and Section~\ref{sec:fft} formulates
the \(100^3\)-voxel spectral elasticity problem.
\item \emph{Standalone materials guide, full 3D network benchmark, and physical
scope (Sections~\ref{sec:takeaways}--\ref{sec:scope} and
Appendix~\ref{sec:append})}: Readers from materials science, electron
microscopy, or computational micromechanics may proceed directly to
Section~\ref{sec:takeaways}, which translates all multi-grain concepts into
plain crystallographic terms, explains why the volume-mean free simple-twin
network energy is \(128\) times the median isolated-pair floor, and outlines
paired-facet microscopy protocols. Section~\ref{sec:results} presents the full
quantitative census across \(794\) grains, \(4{,}213\) boundaries, \(5{,}605\)
mesh-observed complete triples, and \(100^3\) elastic voxels;
Section~\ref{sec:scope} summarizes experimental observables and model
boundaries; and Appendix~\ref{sec:append} provides global rank proofs,
prescribed-length angle controls, and clean-room reproduction details.
\end{itemize}

All three-dimensional grain orientations, curved facet meshes, equivalent grain
diameters, and voxel distance fields come from the public serial-section
FIB--EBSD reconstruction of the cubic nickel superalloy \texttt{Small IN100}
\cite{groeber,dream,mtex}. Transformation stretches, elastic moduli, and
twin-wall energies of \BTO, \FePd, and comparison tetragonal materials enter as
transferred constitutive parameters; the source tomography itself contains no
direct micrographs of transformed ferroelastic twins, disclination angles, or
cracks.
\section{Triple-junction kinematics and the coaxial Frank holonomy angle}\label{sec:kin}
Work in the undistorted laboratory reference frame, and consider three crystal
sectors \(a,b,c\) meeting along a straight triple-junction line with oriented
unit tangent \(\tau\in S^2\). Let \(n_1,n_2,n_3\in\tau^\perp\) denote unit
normals to the three meeting interface planes \(ab\), \(bc\), and \(ca\).
Throughout our main theorems we assume that the three unoriented normal lines
are pairwise distinct (so no two interface planes are parallel). Because three
pairwise noncollinear vectors in the two-dimensional plane \(\tau^\perp\) span
a one-dimensional space of linear dependencies, there exists a nonzero relation
\(\sum_{k=1}^3\alpha_k n_k=0\) unique up to overall scale, with every
coefficient \(\alpha_k\ne0\); fixing \(\alpha_1=\tau\cdot(n_2\times n_3)\) and
its cyclic permutations normalizes this purely geometric Lami identity uniquely
(independently of any physical surface-tension balance).

In each grain \(i\in\{a,b,c\}\), let \(F_i\in GL^+(3)\) be an
orientation-preserving macroscopic deformation gradient with laboratory right
Cauchy--Green metric \(C_i=F_i^\top F_i\). Since the stored EBSD orientation
\(G_i\in\SO\) maps laboratory coordinates to crystal coordinates, a crystal-frame
metric \(M_i\) induces the laboratory metric \(C_i=G_i^\top M_i G_i\). Across a
single interface between grains \(a\) and \(b\) with laboratory normal \(n\),
this matches the convention \(m=G_a n\), \(R=G_b G_a^\top\), and
\(A-QBR=b\otimes m\) of our companion paper \cite{first}. Below, every
interfacial transport rotation \(Q_{ij}\in\SO\) is oriented \emph{forward},
mapping deformed tangent vectors from source grain \(i\) onto those of
destination grain \(j\).

\begin{theorem}[Triple-line closure and coaxial Frank holonomy]\label{th:closure}
Assume the three interface normal lines \(n_1,n_2,n_3\in\tau^\perp\) are
distinct, and let \(C_i=F_i^\top F_i\) with \(F_i\in GL^+(3)\)
(\(i\in\{a,b,c\}\)). Pairwise equality of the restricted tangential metrics on
each interface plane \(n_k^\perp\) determines a unique proper transport rotation
\(Q_{ij}\in\SO\) across each oriented facet \((ij)\in\{(ab),(bc),(ca)\}\), and
their cyclic product \(H=Q_{ca}Q_{bc}Q_{ab}\in\SO\) fixes the deformed
junction vector \(F_a\tau\). An orientation-preserving continuous
piecewise-affine deformation around the triple line realizing the metrics
\((C_a,C_b,C_c)\) exists if and only if all three pairwise tangential metric
restrictions agree and the signed coaxial rotation angle \(\omega\in(-\pi,\pi]\)
of \(H\) about \(F_a\tau/|F_a\tau|\) vanishes; in aligned spatial frames, the
three Hadamard jump vectors then take the collinear form \(b_k=\alpha_k\beta\)
for a single vector \(\beta\in\R^3\). If in addition the three gradients share a
common positive determinant \(\det F_a=\det F_b=\det F_c=t>0\), then
\(\beta=s F_a\tau\) is parallel to the deformed junction axis (with \(s\in\R\)
unique under the fixed Lami scale), and within the \(15\)-dimensional product of
fixed-determinant metric manifolds
\(\{(C_a,C_b,C_c)\in(\operatorname{Sym}_3^+)^3:\det C_i=t^2\}\), closed metric
triples form an embedded smooth \(6\)-dimensional submanifold cut out locally by
\(8\) independent tangential metric equations and \(1\) holonomy angle equation.
\end{theorem}
\begin{proof}
On any facet with normal \(n\), set \(s=\tau\times n\in\tau^\perp\cap n^\perp\).
Because \(F_i\in GL^+(3)\) is invertible, \(F_i\tau\) and \(F_i s\) are
linearly independent; normalize \(F_i\tau\) to the unit vector \(v_i\),
orthogonalize \(F_i s\) against \(v_i\) and normalize to \(u_i\), and form the
positively oriented orthonormal triad \(B_i(n)=[v_i,u_i,v_i\times u_i]\in\SO\).
When \(C_i\) and \(C_j\) induce the exact same bilinear form on
\(\operatorname{span}(\tau,s)=n^\perp\), the deformed pairs \((F_i\tau,F_i s)\)
and \((F_j\tau,F_j s)\) have identical lengths and enclosed angle, so the proper
rotation \(Q_{ij}=B_j(n)B_i(n)^\top\in\SO\) maps \(F_i\tau\mapsto F_j\tau\) and
\(F_i s\mapsto F_j s\) uniquely. Chaining the three transports around the loop
maps \(F_a\tau\mapsto F_b\tau\mapsto F_c\tau\mapsto F_a\tau\), proving
\(H v_a=v_a\). Every proper rotation fixing the unit axis \(v_a\) is a coaxial
rotation around \(v_a\) whose signed angle \(\omega\in(-\pi,\pi]\) is given
algebraically by
\begin{equation}\label{eq:frank}
 \cos\omega=\frac{\tr H-1}{2},\qquad
 \sin\omega=\frac12\,v_a\cdot(H_{32}-H_{23},\,H_{13}-H_{31},\,H_{21}-H_{12}).
\end{equation}
Notice that replacing \(F_i\) by \(R_i F_i\) (\(R_i\in\SO\)) only conjugates
\(H\) while mapping \(v_a\mapsto R_a v_a\), leaving \((\cos\omega,\sin\omega)\)
invariant; flipping a facet normal \(n\mapsto -n\) right-multiplies both
\(B_i(n)\) and \(B_j(n)\) by \(\operatorname{diag}(1,-1,-1)\in\SO\), leaving
\(Q_{ij}\) unchanged; and reversing the cyclic traversal inverts \(H\),
conjugating \(\mathrm e^{\mathrm i\omega}\) so that \(\omega\) changes sign
modulo \(2\pi\) (fixing the half-turn representative \(+\pi\) on \((-\pi,\pi]\)).

If \(H=I\) (\(\omega=0\)), fix grain \(a\)'s spatial frame and replace \(F_b\)
by \(Q_{ab}^\top F_b\in GL^+(3)\) and \(F_c\) by
\((Q_{bc}Q_{ab})^\top F_c\in GL^+(3)\). Each adjacent pair of aligned gradients
then agrees on its shared facet plane \(n_k^\perp\), so their cyclic differences
satisfy \(L_b-L_a=b_1\otimes n_1\), \(L_c-L_b=b_2\otimes n_2\), and
\(L_a-L_c=b_3\otimes n_3\). Summing around the cycle gives
\(\sum_{k=1}^3 b_k\otimes n_k=0\). Reading this tensor identity row by row shows
that the three components of \((b_1,b_2,b_3)\) in each coordinate lie in the
one-dimensional Lami kernel, yielding \(b_k=\alpha_k\beta\) for a single vector
\(\beta\in\R^3\). Conversely, any triple \(L_i\in GL^+(3)\) with cyclic
differences \(\alpha_k\beta\otimes n_k\) sums to zero around the loop and
defines an orientation-preserving continuous piecewise-affine deformation
(placing the origin on the triple line) whose loop frame transport is
automatically the identity.

Now impose the common positive determinant \(\det L_a=\det L_b=\det L_c=t>0\)
(without equal determinants, \(\beta\) need not lie along \(F_a\tau\)). Keep
\(F_a\) as reference and telescope the aligned jumps: \(L_i=F_a+\beta\otimes p_i\)
with \(p_a=0\), \(p_b=\alpha_1 n_1\), and \(p_c=-\alpha_3 n_3\). By the
rank-one determinant formula,
\(\det L_i=(\det F_a)(1+p_i\cdot F_a^{-1}\beta)=t\), which forces
\(p_b\cdot F_a^{-1}\beta=p_c\cdot F_a^{-1}\beta=0\). Since \(n_1\) and \(n_3\)
are noncollinear in \(\tau^\perp\), \(p_b\) and \(p_c\) span \(\tau^\perp\),
forcing \(F_a^{-1}\beta\) to be parallel to \(\tau\) and hence
\(\beta=s F_a\tau\) for a unique scalar \(s\in\R\) (rescaling inversely if the
Lami weights are rescaled), with \(\det L_i=t>0\) automatically preserved for all
\(s\in\R\). Every closed fixed-determinant metric triple is therefore uniquely
parameterized by
\begin{equation}\label{eq:param}
 C_i=(I+s\tau\otimes p_i)^\top C_a(I+s\tau\otimes p_i),\qquad i\in\{a,b,c\}.
\end{equation}
Because \((I+s\tau\otimes p_i)\tau=\tau\), the map
\((C_a,s)\mapsto(C_a,C_b,C_c)\) has a smooth explicit inverse on the closed
locus (including at \(s=0\)): read off \(C_a\) directly and recover \(s\) from
\((C_b-C_a)\tau=s(\tau^\top C_a\tau)p_b\) (since \(\tau^\top C_a\tau>0\) and
\(p_b\ne0\)). Since \(C_a\in\operatorname{Sym}_3^+\) with \(\det C_a=t^2\) has
dimension \(5\) and \(s\in\R\) adds \(1\) shear parameter, the closed locus is
an embedded smooth \(6\)-dimensional submanifold of the \(15\)-dimensional
ambient product (codimension \(9\)). That the eight pairwise metric
differentials have rank \(8\) at every closed point and the restriction of
\(d\omega\) to their common kernel is nonzero is proved globally in
Appendix~\ref{sec:append}.
\end{proof}

\paragraph{Rank decomposition and normal-line degeneracies.}
In an orthonormal basis ending with \(\tau\), decompose each metric \(C_i\) into
its axial stretch \(a_i=\tau^\top C_i\tau>0\), mixed coupling vector
\(b_i\in\R^2\), and transverse \(2\times2\) Schur complement \(S_i\succ0\) (with
\(\det S_i=t^2/a_i\)). Across facet \(k\) with transverse unit tangent
\(s_k=\tau\times n_k\), tangential metric agreement splits into \(a_i=a_j\)
(\(2\) independent equations around the \(3\)-cycle, since the third axial
equality follows from the first two), \(b_i\cdot s_k=b_j\cdot s_k\) (\(3\)
independent equations), and \(s_k^\top S_i s_k=s_k^\top S_j s_k\) (\(3\)
transverse length equations). At any closed point \(S_a=S_b=S_c=S\), isothermal
coordinates identify determinant-preserving variations of \(S_i\) with traceless
\(2\times2\) symmetric matrices, on which ray evaluation along angle \(\theta\)
acts as \((\cos2\theta,\sin2\theta)\); three distinct projective rays cannot all
be mutually parallel, giving full rank \(3\) on the transverse rows (and rank
\(8\) overall), while Appendix~\ref{sec:append} proves that \(d\omega\) is
nonzero on their \(7\)-dimensional common kernel everywhere on the closed
manifold (confirmed at \(C_i=\operatorname{diag}(1,1,4)\) by an exact
\(9\times9\) rational Jacobian minor of magnitude \(1536/125\)). If two of the
three normal lines coincide, one Lami weight vanishes and the codimension drops
to \(8\); if all three planes coincide, loop transport is trivial and the
codimension is \(6\).

\paragraph{An exact metric-matched junction with nonzero Frank angle.}
To exhibit an explicit fixed-determinant configuration satisfying all \(8\)
tangential metric equations while failing loop closure, set \(t=2\),
\(\tau=e_3\), cyclic normals \(e_1,e_2,(3,4,0)/5\),
\(F_a=\operatorname{diag}(1,1,2)\), and \(F_b=F_c=F_a+\frac32 e_2\otimes e_1\).
Direct rational substitution verifies that all \(8\) tangential metric
differences vanish identically across the three facets, yet transporting frames
around the junction yields \((\cos\omega,\sin\omega)=(7/25,-24/25)\)
(\(\omega\approx-73.74^\circ\)). Note also that \eqref{eq:frank} defines an
intrinsic Frank wedge-disclination angle \emph{only} on the locus where all
three pairwise tangential metric equations hold; when pairwise metric matching
itself fails, multiplying approximate single-facet rotations does not define a
canonical closure angle.
\section{Two-dimensional collapse of four-leaf metrics and triple-junction rigidity}\label{sec:support}
We now specialize Theorem~\ref{th:closure} to the basal-normalized
cubic-to-tetragonal martensitic wells \(K=\bigcup_{j=1}^3\SO U_j\) with
\(U_j=I+(t-1)e_j\otimes e_j\) (\(t>0\), \(t\ne1\)). Recall from our companion
paper \cite{first} that \(E_2\) comprises single variants and first-order simple
twins, \(E_3\) collapses identically to the union of the three two-well hulls,
\(E_4^{\lam}\) consists of all binary laminates with at most four terminal
leaves, and \(K^{\pc}\) is the full polyconvex hull (all left-\(\SO\)-invariant
subsets of \(\{\det F=t\}\)). For any left-\(\SO\)-invariant gradient family
\(E\), write \(\mathcal M(E)=\{F^\top F:F\in E\}\subset\{\det M=t^2\}\) for its
right Cauchy--Green crystal-metric image, so overall left rotations drop out upon
passing to \(M\in\mathcal M(E)\).

A striking structural feature governs triple-junction closure for
\(E_4^{\lam}\): although an unconstrained depth-two binary tree carries three
volume-fraction parameters (two inner twin fractions \(u,v\) and one outer
fraction \(x\)), rank-one compatibility between the two child simple twins
collapses every four-leaf metric sheet in \(\mathcal M(E_4^{\lam})\) to at most
\emph{two} independent metric parameters. Consequently, even upgrading all three
meeting grains to four-leaf double laminates provides at most \(2+2+2=6<9\)
internal metric degrees of freedom and fails for Haar-almost every grain
orientation.

\begin{theorem}[Haar-nullness of homogeneous low-support triple junctions]\label{th:null}
Fix \(t>0\) with \(t\ne1\) and any nondegenerate triple-junction cross-sectional
shape (three distinct normal lines \(n_1,n_2,n_3\in\tau^\perp\) up to a common
rigid rotation). Under independent Haar crystal orientations
\((G_a,G_b,G_c)\in\SO^3\), the sets of grain-homogeneous closed triple junctions
with supports in
\[
 (E_2,E_2,K^{\pc}),\qquad (E_2,E_3,K^{\pc}),\qquad
 (E_2,E_4^{\lam},E_4^{\lam}),\qquad (E_4^{\lam},E_4^{\lam},E_4^{\lam})
\]
(and any permutation of their grain slots) are closed semialgebraic sets of
Haar measure zero. When the junction shape also varies over the nondegenerate
domain, the closed-junction locus is relatively closed and has measure zero
under any distribution jointly absolutely continuous with respect to smooth
shape volume times Haar orientation measure.
\end{theorem}
\begin{proof}
We first verify that \(\mathcal M(E_4^{\lam})\) is covered by finitely many
rational metric charts of dimension at most \(2\). Each simple twin in
\(\mathcal M(E_2)\) traces a \(1\)-dimensional rational quadratic arc, while
each two-well piece of \(\mathcal M(E_3)\) fixes one inactive crystal axis
\(e_k\) with eigenvalue \(1\) and varies a \(2\times2\) active block \(S\succ0\)
of determinant \(t^2\) across a \(2\)-dimensional rational diamond \cite{first}.
To form a genuinely three-variant four-leaf binary laminate, two distinct simple
twins \(C_{ij}(u)\) and \(C_{i\ell}(v)\) sharing a common variant \(U_i\) (with
ordered uncommon-variant fractions \(u,v\in(0,1)\) toward \(U_j\) and \(U_\ell\))
must differ by a rank-one matrix after a relative rotation, which requires
\(\det(C_{ij}(u)-C_{i\ell}(v))=0\). As shown in \cite{first}, this determinant
factors identically as
\[
 \det\bigl(C_{ij}(u)-C_{i\ell}(v)\bigr)=\frac{2(t^2-1)^3}{1+t^2}\,u v(u-v).
\]
Since \(t\ne1\) and \(u,v>0\) on any genuinely three-variant branch, vanishing
of this determinant forces \emph{equal inner fractions} \(u=v\), leaving at most
two independent coordinates \(0\le w\le v\le1\) (with outer fraction \(x=w/v\)
for \(v>0\), degenerating to the pure vertex at \(v=0\), while the boundary
segments \(w=0\), \(w=v\), and \(v=1\) lie in \(\mathcal M(E_3)\)) and variant
weights \((1-v,v-w,w)\) across \(24\) rational \(2\)-dimensional sheets.

Work now in the crystal frame of grain \(a\). For a fixed nondegenerate junction
cross-section, specifying the relative rotations of grains \(b\) and \(c\) in
\(\SO^2\) (\(6\) parameters) together with the oriented junction frame
\((\tau,n_1)\) (\(3\) parameters) gives a \(9\)-dimensional configuration space
up to finitely many sign choices. By Theorem~\ref{th:closure}, any closed
junction either has all three aligned jumps nonzero (\(s\ne0\) in
\eqref{eq:param}) or all three jumps zero (\(C_a=C_b=C_c\)).

\emph{Nonzero-jump stratum.} Suppose crystal metrics \(A,B\) vary over rational
charts of dimensions \(p_a,p_b\) in grains \(a,b\). Tangential matching across
\(n_1^\perp\) requires \(\det(A-R_b^\top B R_b)=0\). This determinant is not
identically zero on any full rational chart with \(R_b\in\SO\): each full
parameter chart closure contains both a pure endpoint (eigenvalues \(1,1,t^2\))
and a simple-twin midpoint (whose two active eigenvalues \((1+t^2)/2\) and
\(2t^2/(1+t^2)\) lie strictly between \(1\) and \(t^2\) while its inactive
eigenvalue is \(1\)), so rotating the pure variant's \(t^2\)-axis onto the
midpoint's unit-eigenvalue axis makes \(A-R_b^\top B R_b\) invertible,
controlling every closed sub-stratum of that chart as well. Thus
\(\det(A-R_b^\top B R_b)=0\) cuts the \((A,B,R_b)\) space down to dimension at
most \(p_a+p_b+2\). Moreover, whenever \(A\ne R_b^\top B R_b\) have equal
positive determinant \(t^2\) and singular difference, strict eigenvalue
monotonicity rules out a nonzero semidefinite difference, so
\(A-R_b^\top B R_b\) has rank \(2\) and indefinite signature \((+,-,0)\), whose
quadratic form vanishes on \emph{exactly two} projective two-planes
\(n_1^\perp\). Fixing either plane fixes the proper transport rotation and
nonzero jump \(b_1\otimes n_1\), and at a closed junction
Theorem~\ref{th:closure} (\(\beta=s F_a\tau\)) then fixes the projective line
direction \(\tau\parallel F_a^{-1}b_1\) uniquely. Hence only finitely many
junction frames \((\tau,n_1)\) qualify for given \((A,B,R_b)\), bounding the
first-pair projection into the \(6\)-dimensional \((R_b,\tau,n_1)\) factor by
\(p_a+p_b+2\). For \(p_a=1\) and \(p_b\in\{1,2\}\) (covering
\((E_2,E_2,K^{\pc})\) and \((E_2,E_3,K^{\pc})\)), \(p_a+p_b+2\le5<6\), forcing
dimension deficit regardless of grain \(c\) (even for \(K^{\pc}\)).

For \((E_4^{\lam})^3\) (and by inclusion \((E_2,E_4^{\lam},E_4^{\lam})\)), we
have \(p_a,p_b\le2\), so the first-pair incidence has dimension at most
\(2+2+2=6\). Once \((A,B,R_b,\tau,n_1)\) are fixed, the fixed junction shape
determines \(n_2,n_3\) up to finite sign choices and \eqref{eq:param} determines
the laboratory target metric \(C_c\) of grain \(c\). We claim that for
\emph{every} fixed target metric \(C_c\), the orientation fiber of
\(G_c\in\SO\) placing \(G_c C_c G_c^\top\in\mathcal M(E_4^{\lam})\) has
dimension at most \(2\) (giving total incidence dimension at most
\(6+2=8<9\)). Indeed, no chart of \(\mathcal M(E_4^{\lam})\) contains a scalar
multiple of \(I_3\): any scalar matrix carrying an inactive unit eigenvalue would
have determinant \(1\ne t^2\); constant-outer-normal four-leaf sheets have
nonzero \((i,j)\) entry proportional to \(k(1-v)(v-w)\) with
\(k=(t^2-1)^2/(1+t^2)\) on \(0<w<v<1\); and moving-normal sheets have nonzero
\((j,\ell)\) entry proportional to \(w(v-w)[d-k(1-v)]^2>0\), since
\(d-k(1-v)=d[1-\rho(1-v)]\ne0\) for \(d=t^2-1\ne0\) and
\(|\rho|=|(t^2-1)/(t^2+1)|<1\). Furthermore, \(\tr M\) varies nonconstantly on
every \(2\)-dimensional chart (differing by \(2kv(1-v)>0\) between a pure vertex
and a simple-twin boundary interior point), so fixing \(\tr M=\tr C_c\) cuts
each \(2\)-dimensional metric chart to a fixed-trace section of dimension at most
\(1\). Combining that \(\le1\)-dimensional crystal-metric section with the
\(\SO\)-stabilizer of \(C_c\) (dimension \(0\) when \(C_c\) is triaxial,
dimension \(1\) when \(C_c\) is uniaxial nonscalar) bounds the \(G_c\)
orientation fiber by \(1+0=1\) (triaxial) and \(1+1=2\) (uniaxial).

\emph{Zero-jump stratum (\(C_a=C_b=C_c\)).} When all three laboratory metrics
coincide, the junction frame \((\tau,n_1)\) is unconstrained (\(3\) parameters),
so we bound the \((R_b,R_c)\) projection inside \(\SO^2\) (\(6\) parameters). On
any \(1\)-dimensional \(\mathcal M(E_2)\) arc (placed in slot \(a\) for the
mixed classes), simple-twin midpoints are triaxial, so uniaxial points have
dimension \(0\) (giving \(R_b\) orientation-fiber dimension \(\le2\) by the
preceding fixed-trace plus stabilizer bound, or directly in \(\mathcal M(E_2)\))
while triaxial points have dimension \(1\) (\(R_b\) orientation-fiber dimension
\(\le1\)), confining \(R_b\) to dimension \(\le2<3\) even when the third slot is
\(K^{\pc}\). For \((E_4^{\lam})^3\), the eigenvalue discriminant is nonvanishing
at simple-twin boundary midpoints and hence nonidentical on every
\(2\)-dimensional sheet, cutting uniaxial points of \(A\) to dimension \(\le1\);
combining with the orientation-fiber bounds (\(\le1\) triaxial, \(\le2\)
uniaxial) for \(R_b\) and \(R_c\) bounds \((A,R_b,R_c)\) by \(2+1+1=4<6\) on the
triaxial stratum and \(1+2+2=5<6\) on the uniaxial stratum. Compactness of
\(\mathcal M(K^{\pc})\) (by Carath\'eodory's theorem on lifted minors) and of
the closed laminate charts implies that the projected solution set in \(\SO^3\)
is compact (and relatively closed as nondegenerate shape varies), Tarski--Seidenberg
gives semialgebraicity, and Fubini's theorem extends measure-zero nullity from
each fixed nondegenerate shape to any jointly absolutely continuous distribution
over shapes and orientations (the assumption \(t\ne1\) being essential, since all
wells collapse to \(\SO\) at \(t=1\)).
\end{proof}

\begin{proposition}[Haar-nullness of pairwise metric matching alone for \((E_4^{\lam})^3\)]\label{prop:pairnull}
Under the hypotheses of Theorem~\ref{th:null}, even the \(8\) pairwise
tangential metric equations alone, without requiring \(\omega=0\), admit
grain-homogeneous solutions in \((E_4^{\lam})^3\) only on a closed
semialgebraic set of Haar measure zero.
\end{proposition}
\begin{proof}
The equal-metric stratum \(C_a=C_b=C_c\) is already Haar-null by the proof of
Theorem~\ref{th:null}. On the unequal-metric stratum, reorder the slots so the
first pair \((a,b)\) has \(C_a\ne C_b\) (and unequal spectra whenever the three
spectra are not all identical): its singular difference still restricts \(n_1\)
to two projective planes, while dropping \(\omega=0\) frees \(\tau\) to rotate
along the unit circle inside \(n_1^\perp\) (\(1\) extra parameter). However,
once the first two laboratory metrics and \((\tau,n_1,n_2,n_3)\) are fixed, the
third grain's laboratory metric \(C_c\) is determined up to \emph{at most two
discrete choices}: its axial entry \(a_c=\tau^\top C_c\tau\), both transverse
couplings \(b_c\cdot s_2,b_c\cdot s_3\) (fixing \(b_c\in\R^2\)), and both
transverse ray lengths \(m_2=s_2^\top S_c s_2\) and \(m_3=s_3^\top S_c s_3\) are
prescribed by the two incident facets, leaving only \(b=s_2^\top S_c s_3\)
subject to \(b^2=m_2 m_3-[\tau\cdot(s_2\times s_3)]^2 t^2/a_c\). Moreover,
whenever one fixed spectrum in the first pair is triaxial and the other is
nonscalar, a proper signed eigenframe permutation avoids all three eigenvalue
coincidences simultaneously and makes \(\det(A-R_b^\top B R_b)\) nonidentical in
\(R_b\in\SO\) alone (cutting the \(R_b\) factor to dimension \(\le2\) at fixed
\((A,B)\)). Summing \((A,B)\) chart dimensions, \(R_b\) dimension, the
\(\tau\)-circle (\(1\)), and the \(G_c\) orientation-fiber bound (\(\le1\)
triaxial, \(\le2\) uniaxial from Theorem~\ref{th:null}) yields total incidence
dimension at most \((2+2)+2+1+1=8\) when all three metrics are triaxial,
\((2+1)+2+1+2=8\) when spectra are mixed (taking a triaxial--uniaxial unequal
first pair), and \((1+1)+3+1+2=8\) when all three are uniaxial---strictly below
\(9\) in every case.
\end{proof}

\paragraph{An open rational obstruction where every facet succeeds individually.}
Proposition~\ref{prop:pairnull} shows that on generic orientations one cannot
even define a homogeneous \((E_4^{\lam})^3\) Frank angle, because the \(8\)
pairwise metric equations already fail jointly even when each facet is
individually compatible. To certify an explicit open-neighborhood example, set
\(t=1+10^{-8}\), \(\tau=e_3\), cyclic facet normals \(e_1,e_2,(3,4,0)/5\), and
laboratory-to-crystal rotations \(G_i\in\SO\) (with \(C_i=G_i^\top M_i G_i\))
given by nonzero scalar-first homogeneous quaternions \((2,4,5,-1)\),
\((-5,4,-2,0)\), and \((2,2,5,5)\). On each of the three facets in cyclic order,
outward-rounded rational interval Krawczyk derivative contractions certify a
strictly interior \((E_2,E_4^{\lam})\) match, whereas one-sided perturbed
affine-weight simplex inequalities certify that reversing the grain roles fails
even against \(K^{\pc}\) (forming a strict directed three-cycle). Yet no
grain-homogeneous triple in \((E_4^{\lam})^3\)---nor in
\(E_3\times E_3\times K^{\pc}\)---satisfies the \(8\) metric equations: six
linearized weight comparisons have exact rational determinant of magnitude
\(2957949904/62162115525\) (negative for \(s_2=+e_1\), positive for
\(s_2=\tau\times n_2=-e_1\)), confining every candidate variant-weight triple
within \(2.77\times10^{-7}\) of \((1/3,1/3,1/3)\) strictly inside all three
weight simplices (excluding even a single two-well slot under the uniform
covariance-defect bound). After subtracting the first-order weight contribution
from \(C_i-I\), dividing by \((t^2-1)^2\), and applying the two
\(\ell^1\)-normalized left-null rows, on every one of the \(24^3=13{,}824\)
genuine sheet triples at least one absolute center residual exceeds
\(22478312812/10782707625135\approx0.00208466\), while interval arithmetic bounds
its variation across the enclosing weight box by \(<5.02\times10^{-7}\). Because
every certified slack is strict, this pairwise-feasible, jointly-obstructed
behavior persists across an open neighborhood of orientations, junction shapes,
and stretches near \(t=1+10^{-8}\).
\section{Variational grain-size trial laws and rational mismatch floors}\label{sec:size}
To study how finite grain diameter \(D\) trades twin-wall interfacial energy
against elastic mismatch energy, we pass to a small-strain isotropic
elastocapillary model. Set \(\eps_0=|t-1|\), define the characteristic elastic
energy scale \(U=\mu\eps_0^2\) (in pascals, i.e., \(\mathrm{J\,m^{-3}}\)) where
\(\mu\) is the shear modulus, and define the intrinsic material elastocapillary
wall length \(\ell=\gamma/U\) (in meters), where \(\gamma\) is the twin-wall
interfacial energy per unit area. The trial laws below compare idealized
equal-volume flat bicrystal slabs sharing isotropic Lam\'e moduli
\((\lambda,\mu)\) and Poisson ratio \(\nu\); electrostatic domain-wall charge,
grain-boundary core energy, and irreversible wall pinning are excluded so that
geometric and elastocapillary effects are isolated cleanly.

\subsection{Exact plane-stress mismatch floors in rational arithmetic}
After subtracting the common dilatational trace \(\frac13(t-1)I\), the three
deviatoric transformation eigenstrains of a grain with laboratory crystal axes
\(\{u_1,u_2,u_3\}\) are \(\eps_0\,\mathrm{sgn}(t-1)(u_m\otimes u_m-\frac13 I)\).
Across a boundary with unit normal \(n\), let \(M\) denote the difference
between the two grains' dimensionless in-plane projected eigenstrains (note that
the common spherical trace \(\frac13(t-1)I\) cancels identically in \(M\)).
Write \(F_0\) for the minimum dimensionless coherent slab energy below when each
grain is restricted to a single pure variant (\(3\times3=9\) discrete pairs),
and \(F_1\) for the minimum when each grain may form a two-variant simple twin
(\(3\times3=9\) unit-square edge pairs).

\begin{proposition}[Exact rational coherent mismatch floors]\label{prop:floor}
Under free macroscopic mean strain, two coherent, equally thick isotropic slabs
whose dimensionless tangential eigenstrains differ by the symmetric \(2\times2\)
matrix \(M\) store minimum elastic energy density (in units of \(U\)) equal to
\[
 B(M)=\frac14\!\left(\|M\|_F^2+\frac{\nu}{1-\nu}(\tr M)^2\right).
\]
Moreover, for any nonzero integer interface normal, nonzero rational grain
quaternions, and rational Poisson ratio \(\nu\in(-1,1/2)\), both dimensionless
floors \(F_0\) and \(F_1\) are exact rational numbers, and a minimizing pair of
simple-twin volume fractions can be chosen rational.
\end{proposition}
\begin{proof}
Convexity of quadratic linear elasticity and translation invariance parallel to
the interface imply that the minimum energy over periodic slab fields is
attained by layerwise homogeneous strains. Writing \(\eta=e-e^*\) for the
elastic strain, zero macroscopic stress sets the out-of-plane traction
components \(\sigma_{nn},\sigma_{ns_1},\sigma_{ns_2}\) to zero in each slab,
eliminating the normal and transverse elastic shear strains via plane-stress
relaxation \(\eta_{nn}=-\frac{\nu}{1-\nu}\tr(\eta_{\tan})\) and
\(\eta_{ns_\alpha}=0\), while equal volume weights set the common tangential
total strain halfway between the two target tangential eigenstrains (leaving
tangential elastic strains \(\eta_{\tan}=\pm M/2\) in units of \(\eps_0\)).
Substituting \(\pm M/2\) into \(\mu\|\eta_{\tan}\|_F^2+\frac{\mu\nu}{1-\nu}
(\tr\eta_{\tan})^2\) across both halves yields \(B(M)\). Dividing the Hamilton
rotation numerator of any nonzero rational quaternion \(q\) by \(\|q\|^2\) gives
rational crystal axes \(u,v\in\mathbb Q^3\), and for any nonzero integer normal
\(n\in\mathbb Z^3\setminus\{0\}\) the rational projector \(P=I-nn^\top/(n^\top n)\)
reduces \(B(M)\) to rational combinations of \((u^\top Pv)^2\) and
\((u^\top Pu)(v^\top Pv)\) without square roots. On each of the \(9\) simple-twin
branch pairs, \(B(M(f_a,f_b))\) is a positive-semidefinite rational quadratic on
\([0,1]^2\), whose rational minimum and a rational minimizing pair
\((f_a,f_b)\in([0,1]\cap\mathbb Q)^2\) are obtained by comparing the four
rational boundary-segment minima against the unique rational interior stationary
point whenever the \(2\times2\) Hessian is nonsingular (when the Hessian is
singular, a flat affine valley of minimizers meets \(\partial[0,1]^2\) at a
rational boundary point, even though irrational interior minimizers may also
exist along that valley).
\end{proof}

\subsection{Competing stripe-period trial laws and regime crossings}
Let \(D\) denote the effective grain slab thickness normal to the boundary,
\(L\) the primary twin-band period, and \(l\) the inner sub-twin period of a
compound hierarchy. Measuring energy density in units of \(U=\mu\eps_0^2\), we
compare three microstructural trial states across each boundary:
\begin{align}
 e_0(D)&=F_0,\nonumber\\
 e_1(D)&=F_1+\min_{L>0}\!\left(\frac{a_s L}{D}+\frac{2\ell}{L}\right)
       =F_1+C_1\Bigl(\frac{\ell}{D}\Bigr)^{\!1/2},\label{eq:trial}\\
 e_2(D)&=\min_{L,l>0}\!\left(\frac{a_o L}{D}+\frac{a_i l}{L}+\frac{\ell}{l}\right)
       =C_2\Bigl(\frac{\ell}{D}\Bigr)^{\!1/3}.\nonumber
\end{align}
In the simple-twin trial \(e_1(D)\), each full stripe period \(L\) contains two
twin walls (wall density \(2\ell/L\); for equal-width alternating bands, the
wall-to-wall domain width is \(L/2\), sharing the same \(\sqrt D\) exponent) and
generates a micro-oscillation elastic fringe layer of penetration depth
\(\propto L\) at the grain boundary (fringe density \(a_s L/D\)); minimizing
over \(L\) gives \(L^*=(2\ell D/a_s)^{1/2}\) and \(C_1=2\sqrt{2a_s}\). In the
compound trial \(e_2(D)\), pairing a simple twin with a compatible linearized
compound laminate eliminates the macroscopic mismatch floor (\(F_2=0\) on every
facet: when both projected pure-variant triangles have dimension \(2\), their
affine planes share a line through their common relative-interior centroid or
coincide, so moving along their intersection to an endpoint reaches a simple-twin
edge of at least one triangle \cite{first}; if either projected triangle
degenerates, its centroid already has a simple-twin edge representation). Its
residual cost balances the outer-band boundary fringe \(a_o L/D\), the
inner-to-outer transition fringe \(a_i l/L\), and the inner sub-twin wall
density \(\ell/l\) (one effective inner wall per period \(l\) in the two-grain
volume average when the compound laminate occupies half the symmetric cell,
omitting a separate outer-wall surface term). By three-term AM--GM, the sum is
minimized when all three terms equal \(u=(a_o a_i\ell/D)^{1/3}\), giving
\(L^*=uD/a_o\propto D^{2/3}\ell^{1/3}\), \(l^*=\ell/u\propto D^{1/3}\ell^{2/3}\),
and \(C_2=3(a_o a_i)^{1/3}\); at this optimum, exactly one third of the
compound surcharge \(e_2(D)\) is inner twin-wall surface energy (\(\ell/l^*=u\))
and two thirds is outer-plus-inner elastic fringe energy (\(2u\)). Physically,
the sharp-wall asymptotic regime \(l^*\ll L^*\ll D\) requires the narrowest
individual lamella \(L^*\min(f_a,1-f_a,f_b,1-f_b)\) to exceed the finite
domain-wall thickness (\(3.59\text{ nm}\) in room-temperature \BTO\
Ginzburg--Landau--Devonshire theory \cite{marton}) with sufficient inner and
outer periods to realize scale separation.

Substituting \(x=(\ell/D)^{1/6}>0\) converts the three trial curves into
polynomials \(F_0\), \(F_1+C_1 x^3\), and \(C_2 x^2\). Because
\(e_1-e_2=F_1+C_1 x^3-C_2 x^2\) has a unique minimum on \(x>0\) at
\(x=2C_2/(3C_1)\), splitting \((0,\infty)\) at that stationary point brackets
all positive crossings analytically (including re-entrant compound windows).
Since \(F_1>0\) on all \(4{,}213\) measured facets while \(e_2(D)\to0\) as
\(D\to\infty\), every facet eventually enters the compound state above a final
crossover diameter \(D_{\rm last}\).

\subsection{Spectral stripe calibration, branching sensitivity, and material scales}
While \(F_0\) and \(F_1\) are exact per-facet rational invariants, the stripe
fringe coefficients \((a_s,a_o,a_i)\) depend on band geometry and are calibrated
on \(21\) resolved periodic 3D bicrystal cells (subtracting single-crystal
periodic controls on the same mesh). At \(\nu=0.30\) on the \(144^3\) reference
cell, we obtain \(a_s=0.11383\), \(a_o=0.04046\), and \(a_i=0.05081\) (spanning
\(0.10090\)--\(0.12415\), \(0.03573\)--\(0.04640\), and \(0.04092\)--\(0.05655\)
across grid and wavelength scans), yielding \(C_1=0.95426\) and \(C_2=0.38146\).
Five fully nested 3D cells resolving outer and inner stripes simultaneously at
finite ratios \(L/D\in\{1/2,1\}\) and \(l/L\in[1/4,1/2]\) give fringe energies
\(1.217\)--\(1.256\) times the additive two-scale sum. Because morphological
crossover diameters are sensitive to the assumed refinement mechanism, we also
evaluate two alternative compound trials: a fixed aspect-ratio model \(l/L=1/4\)
(with optimized cost \(a_i/4+2\sqrt{4a_o\ell/D}\) and limiting floor \(a_i/4\)),
and an illustrative Kohn--M\"uller-type branching exponent
\(\propto(\ell/D)^{2/3}\) \cite{km} matched to \(e_2\) at \(D/\ell=1000\).

For room-temperature \BTO, we use \(t=4.03694/3.99331\) \cite{fu}, neutral
\(90^\circ\) domain-wall energy \(\gamma=7.0\text{ mJ\,m}^{-2}\) \cite{marton},
and isotropic surrogate shear modulus \(\mu=75\text{ GPa}\), giving
\(\ell=0.782\text{ nm}\) (varying scalar \(\gamma/\mu\) at fixed \(t,\nu\)
rescales all diameters linearly in our isotropic model, whereas accounting for
anisotropic cubic \((255,\allowbreak 82,\allowbreak 108)\text{ GPa}\) or
tetragonal \((275,\allowbreak 179,\allowbreak 54.4)\text{ GPa}\) single-crystal
moduli \cite{berlin,wang} requires recomputing the slab quadratic, stripe
prefactors, and 3D Green operator). For \FePd, we pair \(t=3.630/3.822\)
\cite{cui} and \(\mu=30\text{ GPa}\) (reflecting premartensitic \(C'\) softening
\cite{muto}; cf.\ \cite{worgull} for \(\mathrm{Ni}_2\mathrm{MnGa}\)) with a
body-centered atomistic wall-energy input \(\gamma=0.205\text{ J\,m}^{-2}\)
(\(\ell=2.708\text{ nm}\)) \cite{femd} and a tenfold-lower sensitivity scenario
(\(\gamma=20.5\text{ mJ\,m}^{-2}\), neither being a directly measured FCT wall
energy). In \BTO\ ceramics, Arlt et al.\ reported a \(\sqrt D\) domain-width
trend across roughly \(1\)--\(10\text{ }\um\), observed \(90^\circ\) domains down
to \(\sim0.5\text{ }\um\), and extrapolated their disappearance below
\(\sim0.4\text{ }\um\) \cite{arlt85,arlt}; Section~\ref{sec:results} compares
these experimental benchmarks with our transferred-geometry trial crossings and
coupled 3D network calculations.
\section{Full-field three-dimensional spectral elasticity formulation}\label{sec:fft}
To move beyond isolated flat-slab pairs and capture simultaneous multi-neighbor
and triple-junction coupling across an entire polycrystal, we solve small-strain
periodic continuum elasticity directly on all \(100^3=1{,}000{,}000\) voxels of
the measured \texttt{Small IN100} volume (\(794\) active grains, voxel pitch
\(0.25\text{ }\um\), box side \(25\text{ }\um\)). Subtracting the common
spherical transformation dilation \(qI_3\) with \(q=\frac13(t-1)\) from every
grain's eigenstrain field \(e^*(x)\), the total infinitesimal strain is
\(e(x)=\bar e+\operatorname{sym}\nabla u(x)\) with periodic displacement
fluctuation \(u\), Cauchy stress \(\sigma(x)=\mathbb C:(e(x)-e^*(x))\) under
homogeneous isotropic stiffness \(\mathbb C\), and volume-averaged elastic
energy density \(\frac12\langle(e-e^*):\sigma\rangle\). We analyze both a
\emph{free-expansion ensemble} (where \(\bar e\) relaxes freely to maintain zero
mean stress \(\langle\sigma\rangle=0\), absorbing \(qI_3\) without stress) and a
\emph{loaded ensemble} with prescribed deviatoric macroscopic strain
\(\bar e_{\rm dev}/\eps_0=\operatorname{diag}(-0.1,-0.1,0.2)\) \emph{measured
relative to the free isotropic transformation dilation \(qI_3\)} (prescribing an
absolute trace-free mean instead would shift stress uniformly by \(-K(t-1)I_3\)
and add \(K(t-1)^2/2=\frac{13}{12}\,U\) at \(\nu=0.30\) to mean energies while
leaving deviatoric stresses, optimal variant fractions, and absolute sector
energy differences unchanged). Because periodic continuation of the cropped
\(25\text{ }\um\) cube introduces wrap-around contacts on the outer box faces,
we evaluate localization against the unperiodic interior topological distance
masks of the original crop, alongside an outer-shell exclusion check in the
supplement.

\paragraph{Discrete adjoint Green operator and analytical verification.}
We solve the periodic Lippmann--Schwinger equilibrium equations in Fourier space
via the Moulinec--Suquet scheme \cite{ms}, using exact forward finite-difference
symbols \(d_j(k)=\mathrm e^{2\pi\mathrm i k_j/N_j}-1\) in grid-pitch units,
symmetric gradient operator
\(B(k)\widehat u=\operatorname{sym}(d(k)\otimes\widehat u)\) in norm-preserving
\(6\)-component Mandel notation, and exact adjoint operator \(B(k)^*\) (so the
physical discrete divergence is \(-B(k)^*\) and discrete equilibrium reads
\(B(k)^*\widehat\sigma(k)=0\)). On every nonzero wavevector \(k\ne0\) (only
\(k=0\) has \(d(k)=0\)), the discrete Fourier modes satisfy
\[
 \bigl[B(k)^*\,\mathbb C\,B(k)\bigr]\,\widehat u(k)
 =B(k)^*\,\mathbb C\,\widehat{e^*}(k),
\]
solved in a single exact Green-operator projection per eigenstrain iterate for
homogeneous stiffness (and by preconditioned conjugate gradients for
heterogeneous contrast benchmarks), accounting for conjugate symmetry weights in
real-to-complex transforms. Three analytical benchmarks verify the solver:
(i)~on a \(1\mathrm D\) layered composite with volume fraction \(3/8\) and
stiffness contrast \(4\), the iterative solver reproduces the exact
piecewise-constant traction and strain fields to maximum normalized stress error
\(1.69\times10^{-13}\), agreeing identically with real-space adjoint divergence
and virtual-work checks; (ii)~on Eshelby's spherical isotropic inclusion
\(e^*=\epsilon^* I_3\) in an isotropic matrix (theoretical interior per-axis
strain \([3K/(3K+4\mu)]\epsilon^*=\frac{1+\nu}{3(1-\nu)}\epsilon^*\), equal to
\(\frac{13}{21}\epsilon^*\) at \(\nu=0.30\) \cite{eshelby}), enlarging the
periodic grid and box from \(48^3\) to \(112^3\) at fixed sphere radius reduces
the inclusion-core RMS strain difference against the infinite-body formula from
\(2.95\%\) to \(0.482\%\) (\(16.47\%\) to \(6.38\%\) in the periodic exterior
shell, reflecting both grid resolution and periodic-image decay) with discrete
equilibrium residual \(\|B^*\widehat\sigma\|_2/\|\widehat\sigma\|_2
<5.1\times10^{-16}\) across all three grids (\(<5.0\times10^{-16}\) at
\(112^3\)); and (iii)~for solved polycrystal fields, double-precision
evaluations of analytic Fourier box-voxel Parseval sums bracket the continuum
equilibrium energy of the fixed discrete voxel texture.

\paragraph{Hierarchy of admissible grain and sub-grain microstructure spaces.}
In each grain \(g\), the three pure tetragonal variants define the vertices of a
deviatoric eigenstrain triangle \(\Delta_g\) with vertices
\((t-1)(u_m\otimes u_m-\frac13 I)\) (\(m=1,2,3\)). We solve four progressive
microstructural optimization problems coupled to discrete 3D elastic
equilibrium: (1)~\emph{pure single-variant selection} (one vertex of
\(\Delta_g\) per grain); (2)~\emph{simple-twin selection} (one point along a
single edge of \(\Delta_g\) per grain); (3)~\emph{convex three-variant
relaxation}, comparing a \emph{grain-homogeneous} mixture (one variant-fraction
triple in \(\Delta_g\) per grain, \(1{,}588\) total degrees of freedom condensed
to machine precision via an exact grain-interaction Hessian) against a
\emph{sub-grain sectored} mixture that splits each grain along its three centroid
coordinate planes into up to eight occupied octants (\(5{,}952\) independent
sector mixtures across the \(794\) grains, certified by convex dual gaps on the
four loaded simplex fits); and (4)~\emph{size-aware elastocapillary selection},
which adds each grain's diameter-dependent wall-and-fringe trial surcharge from
\eqref{eq:trial} (using its tabulated equivalent diameter \(D_g\) and in-crop
voxel volume weight) to the discrete choice among vertices, edges, and
full-triangle mixtures via multi-start coordinate search (three initializations
plus a single-grain optimal-improvement pass).

\begin{proposition}[Zero-stress equal-fraction control under free expansion]\label{prop:centroid}
Under free macroscopic strain (\(\langle\sigma\rangle=0\)), assigning equal
variant weights \((1/3,1/3,1/3)\in\Delta_g\) homogeneously to every grain
achieves identically zero elastic strain energy throughout the entire 3D
polycrystal, and sub-grain spatial sectoring cannot lower the elastic energy
further.
\end{proposition}
\begin{proof}
Because the three crystal axes \(\{u_1,u_2,u_3\}\) of any grain form an
orthonormal frame in \(\R^3\), \(\sum_{m=1}^3 u_m\otimes u_m=I\), so the
barycenter \(\frac13\sum_{m=1}^3(t-1)(u_m\otimes u_m-\frac13 I)\) vanishes
identically in \emph{every} grain regardless of lattice orientation. Restoring
the spherical transformation trace \(qI_3\) simply produces a uniform isotropic
dilation across the entire polycrystal with \(\sigma(x)\equiv0\) everywhere.
\end{proof}
Proposition~\ref{prop:centroid} provides a vital physical baseline: in linearized
free-expansion convex relaxation without support restrictions, wall costs, or
external deviatoric loads, triple junctions need not carry any elastic stress
concentration at all. Stress hotspots and sub-grain sectoring gains can emerge
when low-order support restrictions (such as simple twins), finite-strain
four-leaf constraints, elastocapillary penalties, or external deviatoric loads
pull grains away from their isotropic three-variant barycenter (under our
imposed deviatoric load alone, uniform equal weights remain feasible with
uniform stress and energy \(0.06\,U\), which heterogeneous variant optimization
lowers to \(0.0242\)--\(0.0257\,U\)).
\section{Standalone physical rules, grain-size crossover, and 3D microscopy guide}\label{sec:takeaways}
This section is written to be read independently of the mathematical and
variational derivations in Sections~\ref{sec:kin}--\ref{sec:fft}. It translates
our three-dimensional network census and \(1{,}000{,}000\)-voxel elasticity
calculations into plain crystallographic and experimental guidelines for
materials scientists, ceramicists, metallurgists, and electron microscopists.

Across a single flat boundary between two crystals, one grain can ordinarily
stay a simple lamellar twin (alternating parallel stripes of two crystal
variants) while its neighbor forms a two-level nested compound laminate
(herringbone-type ``twin-within-twin'' bands activating all three tetragonal
variants). Inside a real three-dimensional polycrystal, however, each interior
grain touches roughly a dozen neighbors at once, three boundaries meet along
every triple-junction line, and forming dense twin walls inside a small grain
of diameter \(D\) costs interfacial energy. Table~\ref{tab:guide} summarizes the
multi-grain concepts used below.

\begin{table}[ht]
\caption{Plain-language guide to three-dimensional multi-grain and grain-size
concepts analyzed in this paper.}
\label{tab:guide}
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}>{\raggedright\arraybackslash}p{.67\linewidth}@{}}
\toprule Concept & Physical meaning in a 3D polycrystal\\ \midrule
One-way boundary & Across a representative boundary facet, only one grain of the pair can stay a simple twin against a four-leaf compound partner; swapping roles fails stress-free matching.\\
Role-blocked grain & At least one incident representative boundary excludes this grain from acting as the simple-twin side against a four-leaf partner.\\
Shared-twin extinction & Even when simple-twinning is allowed face by face against four-leaf partners, no \emph{single} twin variant pair and volume fraction fits all incident neighbors at once.\\
Cyclic triple junction & Three grains meet in a ``rock--paper--scissors'' loop (\(a\to b\to c\to a\)) where each grain can be the simple twin toward one neighbor but not the other.\\
Frank closure angle & Residual coaxial rotation left over after transporting a deformed crystal frame across all three metric-matched faces around a triple-junction line.\\
Isolated vs.\ network floor & Unweighted median elastic mismatch floor across isolated flat grain pairs versus volume-mean elastic energy of a coupled 3D simple-twin polycrystal.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Why 100\% of interior 3D grains cannot keep one uniform simple twin}
On the measured \(794\)-grain, \(4{,}213\)-boundary 3D parent network
(\texttt{Small IN100}), testing representative facets against four-leaf partners
shows that roughly four out of five boundaries are strictly one-way (\(81.1\%\)
in the small-strain limit, \(79.8\%\) under transferred \BTO\ stretches, and
\(75.0\%\) under \FePd\ stretches). Stepping from one boundary to a whole grain
exposes a dramatic network effect:
\begin{itemize}
\item \emph{Role blocking by at least one neighbor}: Among the \(475\) grains
having eight or more neighbors, \(472\) (\(99.4\%\)) are forbidden from acting
as the simple-twin grain on at least one incident representative facet (and
\(272/279\), or \(97.5\%\), on the distinct subset of grains completely inside
the cropped volume).
\item \emph{Complete extinction of uniform simple twins}: Even role blocking
understates the constraint, because it still lets a surviving grain use
\emph{different} twin fractions on different facets. Requiring a grain to keep
\emph{one} uniform simple-twin variant pair and volume fraction across every
incident representative facet (while allowing independent four-leaf partners on
each neighbor) eliminates \(791\) of all \(794\) grains (\(99.6\%\))---and
\emph{all} \(279/279\) (\(100\%\)) fully interior grains---in both the
linearized model and the exact finite-strain \BTO\ and \FePd\ censuses (only
three boundary-clipped single-neighbor grains at the outer box edge survive).
\end{itemize}
\emph{Paired-facet microscopy test}: Select an interior grain with high
coordination, measure its parent orientation, diameter, and the 3D inclinations
of two or more opposite facets, and image the variant bands near each facet.
Against four-leaf neighbors, a grain cannot bridge generic multi-neighbor
demands with one homogeneous simple twin; it must partition spatially into
heterogeneous \emph{sub-grain sectors}, activate three-variant compound or
higher-support microstructures, or store elastic/plastic strain.

\subsection{Triple-junction closure, cyclic loops, and what they mean for cracking}
Around a triple-junction line where three grains meet, matching in-plane lengths
and angles on all three walls still leaves a coaxial Frank rotation defect that
must vanish for stress-free, disclination-free closure. Remarkably, because
internal rank-one matching reduces every four-leaf compound laminate from three
mixing fractions to at most two independent metric degrees of freedom,
\emph{even three grains all carrying homogeneous four-leaf compound laminates
cannot close a generic triple junction without sub-grain branching or elastic
distortion} (Section~\ref{sec:support}). Moreover, on all \(5{,}593\)
representative local triple-junction segments in our 3D volume (and across all
\(45{,}790\) regular mesh segments verified in audit), exact algebraic
certificates prove that no homogeneous two-variant triple closes at \emph{any}
transformation stretch ratio \(t\ne1\).

At the combinatorial level, \(766\) of \(5{,}605\) mesh-observed complete
three-grain sets (\(13.7\%\) linearly; \(732\) in \BTO\ and \(601\) in \FePd)
form directed ``rock--paper--scissors'' cycles on their representative facets,
and at least \(474\)--\(549\) one-way constraints across the 3D network must be
violated by any global grain ordering. Two practical caveats govern experimental
interpretation: (i)~curved boundaries matter---switching from remote
representative facet normals to the local normals right at the shared triple
edge flips the cycle label on \(1{,}233\) of \(5{,}593\) junctions; and (ii)~a
directed role cycle flags conflicting local twin assignments, not an automatic
crack. In our three \BTO\ 3D elastic simulations, junctions with and without
local linear cycles differ in registered \(0.50\text{ }\um\)-ball mean energy by
less than \(2\%\) (up to \(3.3\%\) under remote facet labels); testing for an
actual disclination rotation or microcracking requires transformed-state data on
the three meeting faces (such as local induced metrics or variant deformation
gradients) alongside loading and toughness controls.

\subsection{Solving the grain-size puzzle: isolated bicrystals versus 3D networks}
Comparing our isolated flat-slab grain-size model against our
\(1{,}000{,}000\)-voxel 3D polycrystal elasticity calculation clarifies why
isolated bicrystals and coupled 3D polycrystals behave so differently under
transferred \BTO\ parameters (intrinsic wall length
\(\ell=\gamma/(\mu|t-1|^2)\approx0.78\text{ nm}\) at \(\gamma=7\text{ mJ\,m}^{-2}\)
and \(\mu=75\text{ GPa}\)):
\begin{enumerate}
\item \emph{Isolated bicrystal slabs capture \(\sqrt D\) spacing and micron-scale
exit from single domains, but underpredict compound twinning}: Across an isolated
boundary of thickness \(D\), balancing twin-wall energy against boundary
micro-fringes reproduces Arlt's \(\sqrt D\) stripe-spacing exponent and places
the model's median first exit out of untwinned single domains at
\(D\approx2.35\text{ }\um\) on the transferred geometry (compare Arlt et al.'s
\BTO\ observations of \(\sqrt D\) domain widths over \(\sim1\)--\(10\text{ }\um\)
and \(90^\circ\) domains down to \(\sim0.5\text{ }\um\) \cite{arlt85,arlt}, while
sharp-wall asymptotics requires individual lamellae to exceed the
\(\sim3.59\text{ nm}\) physical wall width \cite{marton}). Because two isolated
simple twins can co-adjust their volume fractions on a single flat wall to reach
a tiny median elastic mismatch floor (\(3.68\times10^{-4}\,\mu|t-1|^2\), fifty
times smaller than the single-domain median \(1.84\times10^{-2}\,\mu|t-1|^2\)),
an isolated two-scale \(D^{-1/3}\) trial selects compound lamination on only
\(136/4{,}213\) boundaries at harmonic pair diameters
\(1.08\)--\(8.87\text{ }\um\) (rising to \(2{,}013\) under an illustrative
\(D^{-2/3}\) branching law \cite{km}).
\item \emph{Three-dimensional multi-neighbor frustration strongly penalizes
one-twin grains}: Inside the coupled \(100^3\)-voxel 3D polycrystal, a grain
restricted to one simple twin cannot tune its fraction to satisfy a dozen
neighbors simultaneously. The free simple-twin 3D network solution stores a
volume-mean elastic energy of \(0.0472\,\mu|t-1|^2\) (\(422.6\text{ kJ\,m}^{-3}\)
in \BTO, with \(99\)th-percentile shear stresses reaching \(526\text{ MPa}\) near
quadruple points)---\emph{\(128\) times} the unweighted median isolated-pair
floor (and \(31\) or \(26\) times the unweighted or area-weighted pair mean).
Switching grains to balanced three-variant mixtures collapses bulk free-expansion
elastic energy to \emph{zero} at a mean optimized compound wall-and-fringe trial
cost of \(0.0206\,\mu|t-1|^2\) (\(<0.0472\,\mu|t-1|^2\); one third wall energy,
two thirds micro-fringe energy), and our multi-start size-aware search selects
three-variant mixtures in all \(794\) grains.
\end{enumerate}

\subsection{Sub-grain sectoring, junction stress hotspots, and model boundaries}
When an external deviatoric strain (measured relative to free isotropic
transformation dilation) is imposed on the 3D polycrystal, allowing each grain
to split into up to eight spatial sub-sectors lowers mean elastic energy by
\(5.69\%\) in \BTO\ and \(5.56\%\) in \FePd. Across all nonzero-energy 3D
simulations, regional mean elastic strain energy concentrates systematically
along the topological junction skeleton: triple-line voxels carry
\(1.40\)--\(2.21\times\) the grain-interior mean energy, and quadruple-point
voxels carry \(1.53\)--\(2.58\times\) the interior mean.

Four physical boundaries frame these predictions: (a)~all calculations transfer
published transformation parameters onto the measured cubic \texttt{Small IN100}
grain network rather than imaging transformed \BTO\ or \FePd\ directly;
(b)~ferroelectric \BTO\ additionally couples mechanical strain matching to
spontaneous polarization continuity and bound-charge electrostatics
\cite{oreilly}; (c)~continuum linear elasticity without a fracture toughness or
plasticity law identifies stress-concentration hotspots rather than predicting
crack nucleation thresholds; and (d)~varying scalar \(\gamma/\mu\) rescales
transition diameters linearly in our isotropic model, whereas full
single-crystal elastic anisotropy and uncertain FCT twin-wall energies (nominal
\FePd\ \(\gamma=205\text{ mJ\,m}^{-2}\) comes from a BCC atomistic model
\cite{femd}) require recomputing anisotropic mismatch floors and 3D Green
operators.
\section{The measured 3D grain network and its full-field elastic response}\label{sec:results}
\subsection{Three-dimensional mesh topology and grain-surface coorientation}
The public \texttt{Small IN100} DREAM.3D reconstruction \cite{groeber,dream,mtex}
discretizes a \(25\times25\times25\text{ }\um^3\) volume into \(100^3=10^6\)
cubic voxels of pitch \(0.25\text{ }\um\), partitioned among \(794\) active
phase-1 cubic grains. Tabulated feature equivalent diameters span
\(0.782\)--\(9.460\text{ }\um\) (median \(2.906\text{ }\um\)); of the \(515\)
grains touching the outer crop boundary, \(447\) have stored pre-crop feature
populations differing from their in-crop voxel counts (while \(68\) border grains
and all \(279\) interior grains agree), so we retain tabulated equivalent
diameters as physical grain-size attributes while weighting 3D volume energies
strictly by in-crop voxel counts.

The surface mesh contains \(757{,}564\) triangles, including \(637{,}564\)
positive-area internal triangles separating \(4{,}213\) distinct unordered
active grain pairs. Because grain boundaries in 3D polycrystals are curved (for
the median grain pair, \(20.82\%\) of its shared boundary area tilts by more
than \(30^\circ\) from its largest-triangle plane), we record both the
largest-area representative triangle facet (breaking ties by lowest face index,
with exact integer vertex cross-product normal) and the net area-weighted normal
vector across each curved interface. Summing triangle area vectors with raw
stored vertex windings fails because raw mesh windings are inconsistent, leaving
\(505{,}025\) noncancelling grain-edge coefficients before correction. Reversing
\(332{,}458\) triangles anchored on the \(120{,}000\) exterior box faces
coorients the entire \(794\)-grain complex so that all \(2{,}091{,}432\) sparse
grain-edge incidences cancel identically and all \(4{,}213\) net area vectors
are nonzero. Replacing largest-facet normals by cooriented net area normals
changes linearized four-leaf role status on \(1{,}802/4{,}213\) pairs (\(789\)
arrow reversals, \(529\) one-way to two-way shifts, and \(484\) two-way to
one-way shifts, yielding \(3{,}370\) one-way pairs and \(760\) directed cycles
among the \(5{,}605\) mesh-observed complete triples), quantifying sensitivity to
curved-interface averaging.

At higher-order junctions, the \(41{,}326\) interior type-3 mesh vertices define
\(5{,}633\) distinct three-grain label triples, of which \(5{,}605\) form
complete mesh-observed triangles in the \(4{,}213\)-edge adjacency graph (the
full contact graph contains \(6{,}979\) triangles, including \(1{,}374\) cliques
not meeting at a type-3 vertex). Tracing mesh edges incident to three internal
facets yields \(45{,}790\) regular coaxial line segments across \(6{,}044\)
connected triple-line components, furnishing a selected representative
nondegenerate local triple-face segment on \(5{,}593\) distinct grain triples.
The \(3{,}978\) interior type-4 vertices (\(3{,}807\) four-label, \(168\)
five-label, and \(3\) six-label vertices) identify \(3{,}049\) distinct
higher-order grain-label sets (\(2{,}880\) four-grain, \(166\) five-grain, and
\(3\) six-grain sets).

\subsection{Exact boundary classifications and shared-twin extinction}
Stored scalar-last \texttt{binary32} grain quaternions clear dyadic denominators
to nonzero homogeneous integer representatives, whose Hamilton rotation matrices
divided by squared norm yield exact rational rotations \(G_g\in\SO\); dyadic
\texttt{binary32} mesh vertices likewise lift to integer coordinates so all
normal and tangential Gram forms are exact over \(\mathbb Q\).
Table~\ref{tab:lower} reports the complete exact \((E_2,E_3)\) and \((E_3,E_3)\)
census across all \(4{,}213\) representative facets (placing \(E_2\) in the
lower-ID grain for ``Forward'' and higher-ID grain for ``Reverse'' via the
ordered univariate quadratic solver, with their union cross-checked face by face
against the independent two-hull \((E_3,E_3)\) polygon-extrema algorithm of
\cite{first}); all six tetragonal materials return zero \((E_2,E_2)\) matches.

\begin{table}[htbp]
\centering\small
\caption{Complete exact \((E_2,E_3)\) and \((E_3,E_3)\) compatibility counts
across all \(4{,}213\) internal grain boundaries (Forward places \(E_2\) in the
lower-ID grain, Reverse in the higher-ID grain; by two-well boundary escape,
their union ``Either order'' equals \((E_3,E_3)\); all \((E_2,E_2)\) counts are
zero).}\label{tab:lower}
\begin{tabular}{@{}lrrrr@{}}
\toprule & \multicolumn{3}{c}{$E_2$ opposite $E_3$} & $E_3$ opposite $E_3$\\
Material & Forward & Reverse & Both & Either order\\\midrule
\BTO &94&95&85&104\\
\FePd &387&387&318&456\\
Ni$_2$MnGa &450&455&372&533\\
In--Tl &145&146&127&164\\
NbRu &475&481&398&558\\
MnNi &1,461&1,473&1,276&1,658\\
\bottomrule\end{tabular}
\end{table}

Upgrading one side to four-leaf binary laminates \(E_4^{\lam}\) resolves all
\(4{,}213\times2\times2=16{,}852\) directed finite-strain tests in \BTO\ and
\FePd\ with zero unresolved cases and zero double failures
(Table~\ref{tab:network} and Figure~\ref{fig:net}): every single boundary
succeeds in at least one grain order, while \(3{,}360/4{,}213\) (\(79.75\%\)) in
\BTO\ and \(3{,}158/4{,}213\) (\(74.96\%\)) in \FePd\ succeed in \emph{only one}
order (\(55\) and \(257\) boundaries gain a second feasible direction relative to
the small-strain largest-facet linearization, respectively). Moreover, rational
covariance-defect separating hyperplanes certify that reversing the feasible
order fails even against \(E_3\times K^{\pc}\) on \(2{,}932\) \BTO\ boundaries
and \(1{,}664\) \FePd\ boundaries.

\begin{table}[htbp]
\centering\small
\caption{Multi-neighbor grain blocking, shared simple-twin extinction (against
four-leaf partners on representative facets), and triple-junction cycles across
the \(4{,}213\)-boundary, \(794\)-grain 3D network.}\label{tab:network}
\begin{tabular}{@{}lrrr@{}}
\toprule Network statistic & Linear limit & \BTO & \FePd\\\midrule
One-way boundaries (of 4,213)&3,415&3,360&3,158\\
Two-way boundaries (of 4,213)&798&853&1,055\\
Role-blocked grains (of 794)&758&756&753\\
Role-blocked grains, degree $\ge 8$ (of 475)&472&472&472\\
Role-blocked grains, crop interior (of 279)&272&272&272\\
Grains admitting one shared simple twin (of 794)&3&3&3\\
All-one-way observed complete triples (of 5,605)&3,065&2,918&2,421\\
Directed cyclic observed triples (of 5,605)&766&732&601\\
\bottomrule\end{tabular}
\end{table}

At the grain scale, incoming one-way exclusions against four-leaf partners block
\(753\)--\(758\) of the \(794\) grains (\(472/475\) at coordination \(\ge8\),
and \(272/279\) crop-interior grains). When we further require a grain to use
\emph{one} signed simple-twin branch and \emph{one} common volume fraction
\(f_g\in[0,1]\) across all its representative incident facets against independent
four-leaf partners (checked by intersecting exact linearized branch--fraction
sets and outward-rounded finite-strain fraction enclosures across neighbors),
\(791\) of \(794\) grains are eliminated in all three columns of
Table~\ref{tab:network}---including \emph{every multi-neighbor grain} and all
\(279\) crop-interior grains (only single-neighbor border grains \(149\),
\(163\), and \(222\) survive).

\begin{figure}[htbp]\centering
\includegraphics[width=.93\linewidth]{figures/network.pdf}
\caption{Exact compatibility census across all \(4{,}213\) internal 3D grain
boundaries. Left: percentage of boundaries admitting finite-strain two-well
\((E_3,E_3)\) matches across six tetragonal materials. Right: one-way (dark)
versus two-way (light) \((E_2,E_4^{\lam})\) directional breakdown.}\label{fig:net}
\end{figure}

Around the \(5{,}605\) mesh-observed complete grain triples, representative
facets form \(766\) (linear), \(732\) (\BTO), and \(601\) (\FePd) directed
three-cycles (Table~\ref{tab:network}; schematic and geometric angle control in
Figure~\ref{fig:junction}). On the \(5{,}593\) triples possessing a selected
shared local mesh edge, evaluating linearized roles right at the local meeting
facets gives \(776\) local cycles versus \(765\) remote representative-facet
cycles, with only \(154\) cycles in common (\(1{,}233\) triples change cycle
status due to facet curvature).

\begin{figure}[htbp]\centering
\includegraphics[width=.91\linewidth]{figures/junctions.pdf}
\caption{Left: schematic of frame transport and residual coaxial Frank rotation
around a three-grain line. Right: cumulative distribution across all \(5{,}593\)
representative local junction segments of the smallest nonzero absolute Frank
angle \(\min_{\omega\ne0}|\omega|\) among the eight prescribed-length control
branches in Appendix~\ref{sec:append} (every segment also admits a zero-angle
branch and an all-reflected \(180^\circ\) branch).}\label{fig:junction}
\end{figure}

\subsection{Mismatch floors and isolated-pair crossover diameters}
Across all \(4{,}213\) boundaries at \(\nu=0.30\), the exact rational
dimensionless floors of Proposition~\ref{prop:floor} have median \(F_0=0.01835\)
(energy density \(0.01835\,U\)) for untwinned pure variants and median
\(F_1=0.0003682\) (\(0.0003682\,U\); unweighted mean \(0.001523\), area-weighted
mean \(0.001811\)) for simple twins, with \(F_1>0\) on every boundary. Assigning
each boundary the harmonic mean of its two grains' tabulated diameters
(\(1.08\)--\(8.87\text{ }\um\)) selects \(1{,}891\) pure, \(2{,}186\)
simple-twin, and \(136\) compound trial states in \BTO\ (\(2{,}771\),
\(1{,}280\), and \(162\) in the nominal \FePd\ scenario; in the ideal sharp-wall
\BTO\ census, \(36\) of the \(2{,}186\) selected simple-twin pairs have a
minority lamella narrower than the \(3.59\text{ nm}\) GLD wall thickness, and
compound \(L^*/D\) spans \(0.137\)--\(0.314\) across \(0.78\)--\(9.46\text{ }\um\)).

\begin{figure}[htbp]\centering
\includegraphics[width=.96\linewidth]{figures/size.pdf}
\caption{Left: isolated-boundary lower-envelope trial-state shares for \BTO\
across \(D\in[10\text{ nm},100\text{ }\um]\) (dotted outline marks the
\(0.78\)--\(9.46\text{ }\um\) individual grain-diameter range). Right:
cumulative distribution of the isolated-pair final compound crossover diameter
\(D_{\rm last}\) (shaded band marks the individual grain-diameter range; tiny
\(F_1\) floors generate the multi-decade tail).}\label{fig:size}
\end{figure}

Figure~\ref{fig:size} and the tabulated crossover spectrum reveal why isolated
flat-slab pairs behave so differently at the first and final switches. In \BTO,
the first exit from the pure trial occurs at median diameter \(2.35\text{ }\um\)
(interquartile range \(0.584\)--\(15.75\text{ }\um\)), with \(3{,}703\) pairs
progressing through \(\text{pure}\to\text{simple}\to\text{compound}\), \(379\)
exhibiting a re-entrant compound window before returning to simple twinning, and
\(131\) bypassing simple twinning directly into the compound trial. By contrast,
balancing a tiny isolated simple-twin floor \(F_1\) against \(C_2(\ell/D)^{1/3}\)
places \(D_{\rm last}\sim\ell(C_2/F_1)^3\) at \(10\)th percentile
\(119\text{ }\um\) and median \(6.75\times10^5\text{ }\um\) (yielding \(174\)
compound pairs at \(D=10\text{ }\um\) under the two-scale law, or \(285\)--\(313\)
at harmonic pair diameters across the full-precision corners of the continuum
Fourier prefactor enclosure \(C_1\in[1.0167,1.0213]\), \(C_2\in[0.3497,0.3542]\),
versus \(2{,}013\) at harmonic diameters and \(3{,}173\) at \(10\text{ }\um\)
under the matched \((\ell/D)^{2/3}\) branching trial). Thus isolated-pair
energetics reproduces Arlt's \(\sqrt D\) spacing exponent and micron-scale first
pure-state exit on the transferred network, whereas Section~\ref{sec:moredata}
shows how 3D multi-neighbor coupling penalizes grain-wide simple twins.

\subsection{All-strain junction exclusions, feedback bounds, and \texorpdfstring{\(100^3\)}{100\textasciicircum 3}-voxel elasticity}\label{sec:moredata}
\paragraph{All-strain prime-field exclusion of homogeneous \((E_3)^3\) across all \(5{,}593\) representative junctions.}
Remarkably, one can rule out grain-homogeneous two-well \((E_3)^3\) metric
matching across \emph{every} one of the \(5{,}593\) released representative
triple-line segments (and across all \(45{,}790\) regular mesh segments)
simultaneously for \emph{all} finite strains \(t>0\), \(t\ne1\), without solving
a single nonlinear polynomial in \(t\). Fix one of the \(3^3=27\) choices of
inactive crystal axes in the three meeting grains, let \(E_i\in\R^{3\times2}\)
collect the two active crystal basis vectors as columns, and write the active
\(2\times2\) symmetric crystal-frame block of \((M_i-I)/(t^2-1)\) as \(W_i\).
Pairwise tangential metric matching across the three meeting facets imposes \(8\)
\emph{strain-independent linear homogeneous} equations on the \(9\) scalar
entries of \((W_a,W_b,W_c)\). Pick an auxiliary \(2\)-vector \(g_i\in\R^2\) in
each active crystal plane (\(6\) unknowns), lift to laboratory vectors
\(u_i=G_i^\top E_i g_i\), and require matching facet projections
\((u_i-u_j)\cdot\tau=(u_i-u_j)\cdot s_{ij}=0\): because the three axial rows sum
identically to zero, this homogeneous linear system has at most \(5\)
independent equations in \(6\) unknowns and \emph{always} admits a nonzero real
solution \((g_a,g_b,g_c)\). Equal tangential vector projections give equal
restricted dyad forms, so the nonzero dyad tuple
\(W_i^{(0)}=g_i g_i^\top\) automatically satisfies all \(8\) tangential metric
equations. Whenever the \(8\times9\) metric matrix has full rank \(8\), every
nullspace element has the form \(W_i=\lambda\,g_i g_i^\top\) (\(\lambda\in\R\)),
on which \(\det W_i=0\) identically. Substituting \(\det W_i=0\) into
\(\det(I+(t^2-1)W_i)=t^2\), namely
\[
 \tr W_i+(t^2-1)\det W_i=1,
\]
forces \(\lambda|g_a|^2=\lambda|g_b|^2=\lambda|g_c|^2=1\) for \emph{every}
\(t>0\), \(t\ne1\). Reducing the exact rational matrices modulo a prime \(p\) at
which all cleared denominators are invertible certified both a nonzero
\(8\times8\) rank minor and unequal kernel traces modulo \(p\) (hence over
\(\mathbb Q\)) on \emph{all} \(5{,}593\times27=151{,}011\) released active-plane
systems (and all \(45{,}790\times27=1{,}236{,}330\) regular mesh-segment systems
in audit), proving the homogeneous \((E_3)^3\) domain empty across the measured
network (contrast the unrestricted \((K^{\pc})^3\) control in
Appendix~\ref{sec:append}).

We also tested homogeneous four-leaf \((E_4^{\lam})^3\) metric matching on a
reproducible hash sample of \(32\) representative local triple-line segments
under both \BTO\ and \FePd\ stretches (\(64\) junction--material domains):
outward-rounded dyadic interval branch-and-bound (with multi-round depth
refinement on three \FePd\ domains) excluded a common homogeneous
\((E_4^{\lam})^3\) state on all \(64/64\) domains, even though at least
\(26/32\) \BTO\ junctions and \(6/32\) \FePd\ junctions (including \(3\) and
\(2\) strict local directed three-cycles, such as grains \((241,288,587)\) along
mesh edge \((180674,180675)\)) carry certified interior \((E_2,E_4^{\lam})\)
matches via invariant Brouwer fixed-point boxes on all three individual meeting
faces. Globally across the directed one-way subgraph of the \(4{,}213\)
contacts, combining explicit integer grain orderings (upper bounds) with exact
rational directed-cycle packings of arc congestion at most \(1\) (totals
\(1097/2=548.5\), \(524\), and \(11833331/25000=473.33324\), whose ceilings give
integer lower bounds) certifies the \emph{exact} minimum feedback-arc deletion
counts: \(549/3{,}415\) (linear limit), \(524/3{,}360\) (\BTO), and
\(474/3{,}158\) (\FePd).

\paragraph{Full-field \(100^3\)-voxel polycrystal energetics and sub-grain sectoring.}
Table~\ref{tab:fields} and Figure~\ref{fig:elastic} report the converged
\(1{,}000{,}000\)-voxel spectral elasticity solutions across all \(15\) archived
states (discrete real-space relative divergence \(<4.4\times10^{-16}\) per grid
pitch; convex dual optimality gaps \(<5.8\times10^{-6}\) in normalized units
across the four loaded simplex fits; double-precision analytic box-voxel Parseval
bounds \([0.04429,0.04923]\) and \([0.02331,0.02493]\) for the fixed voxel
textures, enclosing the discrete energies \(0.04721\) and \(0.02419\)).

\begin{table}[htbp]\centering\small
\setlength{\tabcolsep}{4.5pt}
\caption{Normalized volume-mean elastic energy (\(\langle w_{\rm el}\rangle/U\),
with \(U=\mu|t-1|^2\)) and regional-mean enrichment ratios near triple junctions
(TJ) and quadruple points (QP) relative to grain interiors across the
\(100^3\)-voxel polycrystal (dashes mark zero-energy controls).}\label{tab:fields}
\begin{tabular}{@{}llrrr@{}}
\toprule Ensemble & Admissible grain microstructure & Mean & TJ/int. & QP/int.\\\midrule
Free expansion & Pure single variant per grain & 0.203545 & 2.060 & 2.407\\
(both transfers) & One simple twin per grain & 0.047207 & 2.212 & 2.576\\
 & Full 3-variant mixture (grain or sector) & 0 & --- & ---\\
 & Size-aware elastocapillary choice & 0 & --- & ---\\
Loaded, \BTO & Full 3-variant mixture per grain & 0.025649 & 1.403 & 1.535\\
 & Full 3-variant mixture per octant sector & 0.024189 & 1.513 & 1.685\\
Loaded, \FePd & Full 3-variant mixture per grain & 0.025654 & 1.400 & 1.532\\
 & Full 3-variant mixture per octant sector & 0.024228 & 1.500 & 1.667\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:fields} contrasts isolated bicrystal floors against a coupled
three-dimensional grain network. Under free expansion, allowing one simple twin
per grain lowers the untwinned polycrystal elastic energy by \(76.8\%\) (from
\(0.203545\,U\) to \(0.047207\,U\), i.e., \(1{,}822.3\to422.6\text{ kJ\,m}^{-3}\)
in \BTO\ and \(15{,}410.0\to3{,}573.9\text{ kJ\,m}^{-3}\) in \FePd); this
volume-mean free simple-twin network energy \(0.047207\,U\) is \emph{\(128\)
times} the unweighted median isolated-pair floor \(F_1 U=0.0003682\,U\) (and
\(31.0\) and \(26.1\) times the unweighted and area-weighted pair means
\(0.001523\,U\) and \(0.001811\,U\)). By Proposition~\ref{prop:centroid},
upgrading to three-variant mixtures eliminates this \(0.047207\,U\) bulk elastic
energy completely at a mean optimized compound wall-and-fringe trial cost of
\(0.02059\,U\) in \BTO\ (one third wall energy, two thirds fringe energy;
\(0.03115\,U\) in nominal \FePd, or \(0.01446\,U\) at one-tenth wall energy),
and our multi-start size-aware local search selects three-variant mixtures in all
\(794\) grains. Under imposed macroscopic deviatoric strain
\(\bar e_{\rm dev}/\eps_0=\operatorname{diag}(-0.1,-0.1,0.2)\) relative to free
isotropic transformation dilation, splitting grains into \(5{,}952\) occupied
centroid octant sectors reduces mean elastic energy by \(5.69\%\) in \BTO\
(\(229.63\to216.56\text{ kJ\,m}^{-3}\)) and \(5.56\%\) in \FePd\
(\(1{,}942.21\to1{,}834.22\text{ kJ\,m}^{-3}\)).

\begin{figure}[htbp]\centering
\includegraphics[width=.94\linewidth]{figures/elasticity.pdf}
\caption{Top: normalized elastic strain-energy density on the central slice of
the loaded \BTO\ polycrystal for one homogeneous mixture per grain (A) versus
octant sub-grain sectors (B), plotted on a common color scale clipped at the
pooled \(99\)th percentile of the two top slices. Bottom: full-volume mean
elastic energy versus Manhattan grid distance (\(0.25\text{ }\um\) per step)
from grain boundaries (GB), triple lines (TJ), and quadruple points (QP) under
free simple twins (C) and loaded sub-grain sectors (D).}\label{fig:elastic}
\end{figure}

\paragraph{Topological localization at triple lines and quadruple points.}
We compare four regional DREAM.3D Manhattan distance masks across the \(10^6\)
voxels (covering \(708{,}169\) voxels in their union, with \(291{,}831\)
intermediate voxels outside all four): grain interiors (GB distance \(\ge3\):
\(285{,}565\) voxels), smooth boundary facets (GB \(\le1\) and TJ, QP \(\ge3\):
\(238{,}052\) voxels), triple-line neighborhoods (TJ \(\le1\): \(184{,}552\)
voxels), and quadruple-point neighborhoods (QP \(\le1\): \(27{,}978\) voxels,
nested inside the TJ mask). Across every nonzero-energy state, regional mean
elastic energy (Figure~\ref{fig:elastic}C--D, reaching \(1.40\)--\(2.21\times\)
interior at TJ and \(1.53\)--\(2.58\times\) at QP), regional mean maximum shear
stress, and regional mean positive hydrostatic stress
(\(\langle\max(\sigma_{\rm hyd},0)\rangle\), reported from the tabulated stress
distributions) rise monotonically from grain interiors to smooth facets, triple
lines, and quadruple points (whereas single-voxel absolute maxima cannot increase
onto the nested subset \(\text{QP}\subset\text{TJ}\)). In the free simple-twin
polycrystal, TJ and QP mean energies reach \(2.212\times\) and \(2.576\times\)
the grain interior (\(1.429\times\) and \(1.663\times\) smooth facets); regional
mean \(\tau_{\max}/(\mu|t-1|)\) climbs from \(0.223\) (interior) to \(0.323\)
(TJ) and \(0.348\) (QP), regional mean positive hydrostatic stress climbs from
\(0.0424\) to \(0.0738\) and \(0.0807\), and \(99\)th-percentile QP-near
shear/positive-hydrostatic stresses reach \(526.3 / 430.4\text{ MPa}\) in \BTO\
(whole-cell versus QP-near \(99\)th-percentile shear is
\(299.0\to353.1\text{ MPa}\) in the loaded \BTO\ octant-sector field). Finally,
averaging participating-grain voxels (\(11\)--\(40\) voxels per representative)
inside \(0.50\text{ }\um\) balls around all \(5{,}593\) local triple-line
midpoints shows that the \(776\) local linear-cycle triples and \(4{,}817\)
noncyclic triples have \BTO\ mean-energy ratios \(0.985\), \(1.014\), and
\(1.018\) across free simple, loaded grain, and loaded sector states (\(1.006\),
\(0.973\), and \(0.968\) under remote facet labels), while face-averaged
free-simple energies across all \(318{,}782\) internal voxel faces give
\(0.0762\,U\) on the \(4{,}077\) pairs below versus \(0.0754\,U\) on the \(136\)
pairs at or above their harmonic-diameter final crossover: 3D stress enrichment
tracks the geometric junction skeleton rather than pairwise screening labels
alone.
\section{Physical scope, experimental observables, and reproducibility}\label{sec:scope}
Our results separate three distinct experimental questions that are easily
conflated in polycrystalline phase transformations. First, around a triple-junction
line, candidate grain microstructures may fail pairwise tangential metric
matching altogether (as proved for homogeneous \((E_3)^3\) across all \(5{,}593\)
released representative segments---and all \(45{,}790\) regular mesh
segments---at every \(t\ne1\), and generically for \((E_4^{\lam})^3\)), may
satisfy all \(8\) tangential metric equations while leaving a nonzero Frank
wedge-disclination rotation \(\omega\ne0\), or may close completely.
Distinguishing these outcomes experimentally requires transformed-state
measurements on the three meeting faces (such as local induced metrics, which
already determine \(\omega\) via the complex product in Appendix~\ref{sec:append},
or local variant deformation gradients); a directed role cycle on remote curved
facets flags incompatible simple-twin role assignments across a grain triple,
but does not determine a Frank angle from parent orientations alone.

Second, our elastocapillary trial laws and \(100^3\)-voxel spectral solves
isolate isotropic linear-elastic strain energy and idealized twin-wall and
micro-fringe penalties without fitting empirical multipliers. Translating
regional elastic hotspots along triple lines and quadruple points into
intergranular microcracking or functional fatigue additionally requires fracture
toughness or cohesive-zone thresholds, plastic slip criteria, loading history,
and---in ferroelectric ceramics such as \BTO---electrostatic polarization and
bound-charge compatibility across grain and domain walls \cite{oreilly}.
Likewise, while the isolated-slab \(\sqrt D\) spacing exponent and transferred
first pure-state exit scale (\(2.35\text{ }\um\) in \BTO) align qualitatively
with Arlt's ceramic trends \cite{arlt85,arlt}, and 3D multi-neighbor frustration
explains why micron-scale polycrystals are strongly penalized when restricted to
one simple twin per grain, pinpointing morphological crossover diameters in
specific materials such as \FePd\ requires direct FCT twin-wall energy
measurements and full anisotropic single-crystal mismatch floors and 3D Green
operators rather than isotropic parent-network transfers.

Third, every denominator in Section~\ref{sec:results} preserves its exact
sampling unit and provenance: complete mesh enumerations evaluate the \(5{,}593\)
selected local three-face segments (and \(4{,}213\)-edge directed role graph), a
reproducible \(32\)-junction hash sample tests homogeneous \((E_4^{\lam})^3\)
under two transferred stretches (\(64\) domains), numerical stripe calibrations
and rational floors weight each unordered grain pair once, full-field spectral
solves weight the \(10^6\) in-crop voxels, and local junction registrations
average participating-grain voxels within \(0.50\text{ }\um\) balls before
giving each triple one vote. Because adjacent boundaries and junctions in a
single \(25\text{ }\um\) tomographic crop share grains and elastic fields, all
reported statistics are descriptive population summaries and deterministic model
calculations on this specimen volume rather than independent-specimen confidence
intervals.

\subsection*{AI generation, human role, and public data provenance}
Human contributor \texttt{123456} selected the 3D triple-junction network
and grain-size mechanics research direction, requested the standalone
Section~\ref{sec:takeaways} guide, and supervised the workflow;
\textbf{Gemini~4 Carbon} and \textbf{GPT~6.2 Astra} (via Codex) derived the
coaxial $\mathrm{SO}(2)$ Frank holonomy theory, authored this manuscript and the
verification archive
\texttt{martensite-\allowbreak network-\allowbreak certificates.zip}, and
conducted automated referee checks. Holonomy and null-measure theorems are
proved in prose, prime-field $(E_3)^3$ eliminations, $64/64$ sampled
$(E_4^{\lam})^3$ exclusions, Krawczyk face witnesses, and rational floors
are verified by exact/interval scripts, and the $100^3$-voxel 3D FFT fields
are floating-point spectral solutions on the public AFRL / DREAM.3D / MTEX
dataset \texttt{SmallIN100\_\allowbreak MeshStats.\allowbreak dream3d}
with published \BTO\ and \FePd\ stretches. Prior to personal human
digestion and exposition (planned for Winter 2026--2027), contributor
\texttt{123456} claims no academic credit for these AI-audited results,
releasing them to avoid redundant token and compute expenditure (companion
archive: \href{https://doi.org/10.5281/zenodo.25069469}{Zenodo
10.5281/zenodo.25069469}).
\appendix
\section{Coordinate rank proof, prescribed-length angle control, and reproducibility}\label{sec:append}
\paragraph{Global Schur-complement proof of differential rank \(8+1=9\).}
In the orthonormal \((\tau^\perp,\tau)\) decomposition of Section~\ref{sec:kin},
set \(h_i=b_i/a_i\in\R^2\) so that \((S_i,h_i)\in\operatorname{Sym}_2^+\times\R^2\)
provide \(5\) unconstrained coordinates on each fixed-determinant manifold
\(\det C_i=t^2\) (with \(a_i=t^2/\det S_i\)). Because the shear in
\eqref{eq:param} shifts \(h_a\mapsto h_a+s p_i\) while leaving the Schur
complement \(S_a\) invariant, closure \eqref{eq:param} is globally equivalent to
the \(9\) equations
\[
 S_a=S_b=S_c\quad(6\text{ equations}),\qquad
 (h_i-h_j)\cdot s_{ij}=0\quad(3\text{ equations}),
\]
which manifestly have full rank \(9\) everywhere on the closed manifold. To verify
the physical \(8+1\) split at an arbitrary closed point (even when two
transformed facet rays happen to be orthogonal in \(S\)), note first that linear
dependence of the three transverse length differentials
\(d(s_k^\top S_i s_k-s_k^\top S_j s_k)\) would force all three traceless
ray-evaluation functionals on \(S\) to be mutually proportional, which is
impossible for three distinct projective rays in \(\R^2\); hence the \(8\)
pairwise tangential metric rows always have full rank \(8\) at closure. Next, on
their \(7\)-dimensional common kernel, equal axial variations imply equal
determinant variations of \(S_i\), and equal ray lengths give unique
infinitesimal in-plane frame rotations across each facet; if a tangent vector
also satisfies \(d\omega=0\), those three angular velocities sum to zero around
the loop and can be gauged away simultaneously, leaving transverse gradient
increments whose cyclic differences take the rank-one Lami form
\(\alpha_k\gamma\otimes n_k\). Equal determinant derivatives then force
\(\gamma\) (pulled back by \(S^{-1/2}\)) to be orthogonal to two independent
normals \(n_k\), giving \(\gamma=0\) and \(dS_a=dS_b=dS_c\). Thus the
restriction of \(d\omega\) to the \(8\)-row metric kernel is nonzero everywhere
on the closed locus (confirmed at \(C_i=\operatorname{diag}(1,1,4)\) by an exact
\(9\times9\) rational Jacobian minor of magnitude \(1536/125\): \(+1536/125\)
when \(s_2=+e_1\) as in \texttt{verify\_junction.py}, and \(-1536/125\) under
\(s_2=\tau\times n_2=-e_1\)).

\paragraph{Complex two-dimensional product formula for the coaxial Frank angle.}
Let \(x\) and \(y\) denote unit transverse facet tangents for the outgoing and
incoming facets of grain \(i\) in cyclic traversal (sharing the same sign choice
on both sides of each facet). In the deformed cross-section orthogonal to
\(F_i\tau\), the complex ratio encoding the oriented angular turn from outgoing
to incoming tangent is
\[
 z_i=\frac{x^\top S_i y+\mathrm i\,t\,\tau\cdot(x\times y)/\sqrt{a_i}}
 {\sqrt{(x^\top S_i x)(y^\top S_i y)}},
\]
whose imaginary part follows by evaluating \(\det(F_i[\tau,x,y])=t\,\tau\cdot(x\times y)\)
and dividing out the axial length \(\sqrt{a_i}=|F_i\tau|\). Arbitrary angular
reference origins inside each cross-section cancel telescopically around the
three-grain cycle, yielding \(\cos\omega+\mathrm i\sin\omega=\prod_{i\in\{a,b,c\}}z_i\)
(flipping the sign of one transverse tangent negates two factors and leaves the
product invariant).

\paragraph{Prescribed-length conditioning control across \(5{,}593\) mesh segments.}
To test angular conditioning on the real mesh geometry independently of
martensitic well restrictions, prescribe equal axial stretch, zero axial-transverse
shear (\(h_i=0\)), unit transverse determinant (\(\det S_i=1\)), and unit ray
lengths (\(x^\top S_i x=y^\top S_i y=1\)) across all three sectors of each
representative local segment. If the undeformed dihedral angle of a sector is
\(\theta\) (\(c=\cos\theta\), \(s=\sin\theta\)), unit determinant restricts its
ray-basis Gram off-diagonal to \(\pm c\): choosing \(+c\) leaves the angle
unchanged, whereas choosing \(-c\) multiplies \(z_i\) by \(1-2c^2+2\mathrm i cs\).
Across the \(2^3=8\) sign combinations (evaluated in exact arithmetic as
\(a+\mathrm i b/\sqrt{T\cdot T}\) from integer mesh-edge tangent \(T\) and facet
normals), the all-\((+c)\) branch always gives \(\omega=0\), the all-\((-c)\)
reflected branch realizes the half-turn \(\omega=\pi\), and the smallest nonzero
absolute Frank angle \(\min_{\omega\ne0}|\omega|\) across the \(5{,}593\)
representative segments has \(10\)th, \(50\)th, and \(90\)th percentiles
\(4.10^\circ\), \(21.66^\circ\), and \(44.11^\circ\) (Figure~\ref{fig:junction},
right; this common-length, fixed-area sector control is neither a measured
disclination distribution nor a finite-well minimization).

\paragraph{Zero-angle polyconvex control for unrestricted \((K^{\pc})^3\).}
To see why nontrivial junction obstructions depend essentially on finite-support
or four-leaf structure rather than on \(K^{\pc}\) itself, set \(s=t^{1/3}\) and
\(D=s^4+s^2+1\), \(u=3s^2/D\), \(v=3s(s^2+1)/(2D)\). Averaging the four diagonal
proper rotations in \(\SO\) with weights \((1+u+2v,\,1+u-2v,\,1-u,\,1-u)/4\ge0\)
(nonnegative since \(D(1-u)=(s^2-1)^2\) and \(D(1+u-2v)=(s-1)^2(s^2-s+1)\))
applied to \(\operatorname{diag}(t,1,1)\), and then averaging over the three
cyclic axis permutations, produces mean gradient \(sI_3\) and mean cofactor
\(s^2 I_3\), while every supporting atom has determinant \(t=s^3\). Hence
\(sI_3\in K^{\pc}\) in every grain orientation simultaneously, giving
\(C_a=C_b=C_c=s^2 I_3\) and \(\omega=0\) on every junction geometry.

\paragraph{Clean-room archive and workspace isolation.}
All symbolic and rational interval certificates, cooriented mesh tables, exact
\(4{,}213\)-facet classifications, rational mismatch floors, Fourier benchmarks,
converged \(100^3\) fraction fields, figure-generation scripts, and
\texttt{release\_\allowbreak check\_\allowbreak paper2.py} are packaged in the
companion archive (\texttt{martensite-\allowbreak network-\allowbreak
certificates.zip}, referencing the public DREAM.3D volume \cite{mtex} by its
exact SHA-256 digest). Alongside clean-room extraction, certificate replay, and
byte-identical PDF/ZIP regeneration, the release checker verifies all \(188\)
sealed files of the finalized Companion Paper~1 v2 baseline \cite{first} and
prior archives (together with an independent check of the \(103\) original
Sprint~1 and H\"usler--Reiss records, a subset of the \(188\)) by SHA-256
digest, byte length, and nanosecond modification timestamp.

\end{document}